\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=5.78in,textheight=8.53in,headheight=15pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,array,booktabs,fancyhdr,xcolor}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\definecolor{ink}{HTML}{182C3D}
\definecolor{sea}{HTML}{126059}
\hypersetup{colorlinks=true,citecolor=sea,urlcolor=sea,linkcolor=ink,
pdfauthor={Haozun Huang},
pdftitle={Single-Exponential Auxiliary Dimensions for Hodge and Tate Tensors of Abelian Varieties},
pdfsubject={Auxiliary abelian varieties, critical codimension and arithmetic specialization},
pdfkeywords={Hodge tensors, Tate classes, abelian varieties, Mumford-Tate groups, Weil type, Honda-Tate theory, Frobenius tori}}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{ex}[thm]{Example}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\one}{\mathbf 1}

\newcommand{\Hg}{\operatorname{Hg}}

\newcommand{\Sp}{\operatorname{Sp}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\den}{\operatorname{den}}

\newcommand{\der}{\mathrm{der}}
\newcommand{\hd}{\mathrm{Hdg}}
\newcommand{\ta}{\mathrm{Tate}}
\newcommand{\nc}{\mathrm{nc}}

\newcommand{\fs}{\mathfrak s}
\newcommand{\slie}{\mathfrak{sl}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\bin}[2]{\binom{#1}{#2}}
\newcommand{\dual}{^{\vee}}
\newcommand{\orcid}{\href{https://orcid.org/0009-0001-3656-0400}{0009-0001-3656-0400}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Single-Exponential Auxiliary Dimensions\\[4pt]
for Hodge and Tate Tensors\\[4pt]
of Abelian Varieties\par}
\vspace{13pt}
{\large\textsc{Haozun Huang}\par}
\vspace{4pt}
{\small ORCID \orcid\quad$\cdot$\quad Version 1.0.0\quad$\cdot$\quad December 22, 2026\par}
\end{center}
\vspace{4pt}
\begin{abstract}
How much auxiliary abelian dimension is needed to generate the Hodge
tensors of an abelian variety from classes of bounded codimension?
We allow all powers, permutations and polarized contractions, and
charge for each auxiliary variety only once. For fixed codimension
bound $r\ge2$, the largest finite cost in dimension $g$ is
$2^{\Theta_r(g)}$, even among products without CM factors. The same
order holds for potential Tate tensors in every fixed positive
characteristic. We determine the critical codimension over $\C$ from
the simple representations, the Hodge circle and the connected
center. Integral character relations give exact costs for unitary
families. For every even $n\ge6$ we construct a number-field example
of balanced Weil type whose infinite cost for $2\le r<n/2$ becomes
finite on a density-one set of reductions. Its binary logarithm there
is $nH_2(1/(2r))+O_r(\log n)$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $A$ be an abelian variety. Suppose we can use every Hodge class
of codimension at most two on every power of $A$. What can be gained
by adjoining a second abelian variety $B$, using classes on powers of
$A\times B$, and contracting away the new factors? For some $A$ the
answer is already visible in a single determinant. For others, a
determinant can be recovered only after one supplies a representation
of exponentially large dimension.

We measure this cost by $\dim B$. A copy of $H^1(B)$ may occur as
often as needed, since powers are free. A product of two eightfolds illustrates the distinction between
the number of occurrences and the dimension supplied. Each eightfold
has all its Hodge tensors generated by pairings. Their product can
require $169$ auxiliary dimensions at codimension two. Replacing the
eightfolds by suitable sixteenfolds raises the answer to $17{,}377$.
Both numbers will be obtained by integral linear algebra.

\subsection{Two measures of generation}

Write $b_r(A)$ for the minimum of $\dim B$ when the inputs have
codimension at most $r$, with value $\infty$ if there is no such $B$.
Over $\C$ we use rational Hodge classes. Over $\overline{\F}_p$ we
use potential Tate classes, allowing passage to any finite field of
definition. In both settings we use all powers of the product,
tensor products, linear combinations, permutations, polarizations
and their contractions. Section~\ref{sec:model} gives the precise
tensor formulation. We use superscripts $\hd$ and $\ta$ when both
settings occur. The other measure is
\[
 R(A)=\min\{r\ge1:b_r^{\hd}(A)<\infty\}.
\]
It records how soon generation becomes possible. Even at a fixed
value of $R$, the cost at the first possible degree can vary greatly.

Jiang \cite[Theorem 1.1]{J} determined $R$ under a self-duality
hypothesis on the individual simple Lie factors. His orthogonal
exceptions and his obstruction for balanced Weil type, including
$\SU(3,3)$, will play distinct roles below. The former detect a
component of a normalizer. The latter detects a scalar that acts on
a determinant. We give a criterion for such a scalar to matter in
the presence of a nontrivial connected center. Keeping track of the
rational dimensions of the representations used to remove the
obstructions leads to a uniform bound.

For $g\ge1$ let $B_r^{\hd}(g)$ be the supremum of the finite
$b_r^{\hd}(A)$ in dimension $g$. Write $B_r^{\nc}(g)$ for the same
supremum restricted to varieties with no simple CM factor up to
isogeny. For a prime $p$ let $B_{r,p}^{\ta}(g)$ be the supremum of
$b_r^{\ta}(A)$ over all $g$-folds over $\overline{\F}_p$. Put
\[
 H_2(x)=-x\log_2 x-(1-x)\log_2(1-x).
\]

\begin{mainthm}[Growth]\label{thm:growth}
Fix $r\ge2$. Each of the three functions $B$ above satisfies
$\log_2 B(g)=\Theta_r(g)$ as $g\to\infty$. More precisely,
\begin{align}
 \liminf_{g\to\infty}\frac{\log_2 B(g)}{g}
 &\ge
 \begin{cases}
 H_2(1/(r+1))&\text{in both complex cases},\\
 H_2(1/(2r))&\text{in characteristic }p .
 \end{cases}                                      \label{eq:entropy}\\
 B(g)&\le 2^{700}(g+1)^{14}\,3^g .                 \label{eq:univ}
\end{align}
The upper bound is independent of $p$ and $r$.
\end{mainthm}

At $r=2$ the lower rates are $0.918295\ldots$ and
$0.811278\ldots$, respectively. The constant in \eqref{eq:univ}
is deliberately generous. The two proofs of the upper bound use
different ways of counting conjugates. Over $\C$ a partial
assignment to $g$ signs has at most $3^g$ possibilities. Over a
finite field we use balanced sums of signed digits of integral
relations. The saving from balancing absorbs a common denominator
that need not be polynomial in $g$.

\subsection{The threshold and the cost at the threshold}

Let $V=H^1(A,\Q)$, $G=\Hg(A)$, and let $L$ be the full centralizer
of $\End_{\rm HS}(V)$ in the symplectic group of a polarization.
For each simple ideal of $\Lie(G^{\der})_\C$ one can read off the
highest weights in $V_\C$ and the spectrum of the Hodge circle.
In type $D$ let $d_D$ be the largest rank of an ideal subject to
the orthogonal obstruction of \S\ref{sec:threshold}. In type
$A_{n-1}$ call an ideal \emph{restricted} if some active conjugate
has signature $(p,q)$ with $\min(p,q)\ge2$. Only standard and dual
labels are then possible. It contributes
$\max_{\rm active}\max(p,q)$ to $d_A$ precisely when its signed
standard count is nonzero on the relation lattice of the connected
central characters. We take the maximum of the contributions, or
zero for an empty set. The full definitions are in
\eqref{eq:center}--\eqref{eq:thresholddata}.

\begin{mainthm}[Critical codimension]\label{thm:threshold}
For every complex abelian variety of positive dimension,
\[
 R(A)=
 \begin{cases}
 1 & G=L,\\
 \max\{2,d_D,d_A\}&G\ne L .
 \end{cases}
\]
\end{mainthm}

In the first case $b_1(A)=0$. In the second, the bound in
\eqref{eq:univ} already applies at $r=R(A)$.
An inactive embedding has no effect on the maximum defining $d_A$.
An active embedding of signature $(1,n-1)$ can attain that maximum
even when a different embedding is responsible for the restriction
to standard and dual labels. This distinction is useful in families
with several real places.

To state the cost results, fix $K=\Q(i)$. Let $X_n$ be a Hodge
generic $n$-fold of signature $(1,n-1)$ for the diagonal Hermitian
form of \S\ref{sec:middle}, and let $E$ be a CM elliptic curve for
$K$. Put $f_{n,r}=b_r(X_n\times E)$. A product of independent
generic points below means a Hodge generic point of the product
of the indicated domains. Its factors share the specified action
of $K$. For odd $k\ge3$, let $M_k$ be the simple factor obtained
by descent of the middle exterior power for $X_{2k}$.

\begin{mainthm}[Unitary costs]\label{thm:unitary}
The following statements hold over $\C$.
\begin{enumerate}
\item The abelian variety $M_k$ has dimension $\tfrac12\bin{2k}k$,
has endomorphism algebra $\Q$, and satisfies
\[
 b_1(M_k)=\infty,\qquad b_2(M_k)=2k,\qquad b_3(M_k)=0 .
\]
\item For $n\ge4$ and $r\ge2$ the integer minimum
\eqref{eq:singleprice} computes $f_{n,r}$. For fixed $r$ one has
\[
 f_{n,r}\sim\bin n{\ceil{n/(r+1)}} .
\]
\item For $Y=\prod_{i=1}^m X_{n,i}$ with $m\ge2$ independent
factors, $b_1(X_{n,i})=0$ and
\[
 b_r(Y)=m f_{n,r}+\varepsilon_{n,r,m},\qquad
 \varepsilon_{n,r,m}\in\{0,1\}.
\]
The test \eqref{eq:jointtest} determines the correction for every
$r\ge2$. It is always one for $r=2$. For independent $X_n,X_3$,
\[
 f_{n,r}\le b_r(X_n\times X_3)\le f_{n,r}+1,
\]
with the upper endpoint attained for $r=2$.
\item In the totally active unitary family of
\S\ref{sec:signatures}, suppose $n\ge5$ is odd, all signature
differences have absolute value one and the determinant characters
are dependent. For the CM variety $C$ of distinct determinant
characters one has
\[
 R(X)=H=(n+1)/2,\qquad b_H(X)=\dim C+b_H(C).
\]
This gives simple non-CM varieties of exponentially growing cost
at a fixed critical codimension.
\end{enumerate}
\end{mainthm}

The threefold in part (3) has a specific function. Its determinant
supplies a central character of weight one, yet the threefold has
no CM factor. Thus the dimension in the first lower bound of
\eqref{eq:entropy} is $n+3$ rather than the dimension $2n$ of a
product of two equal-sized factors.

\subsection{Reduction and the price of a Frobenius orbit}

The Hodge group controls a fixed complex fiber. At a typical finite
place the multiplicative relations among Frobenius eigenvalues
reflect a maximal torus. In passing to this torus one can lose an
outer automorphism obstruction, or turn an impossible determinant
into an expensive one.

\begin{mainthm}[Good reduction]\label{thm:reduction}
For every even $n\ge6$ there exists an absolutely simple abelian
$n$-fold $X$ of balanced Weil type over a number field with the
following property. After a finite extension, on a set of good
places $v$ of natural density one, simultaneously for $2\le r<n/2$,
\[
 b_r^{\hd}(X_\C)=\infty,\qquad
 c_n\bin ns\le b_r^{\ta}(X_v)
 \le 1+2s\left(ns+\sum_{j=2}^s\bin nj\right),
 \quad s=\ceil{\frac{n}{2r}},
\]
where $c_6=1/2$ and $c_n=1$ for $n\ge8$. In particular, for fixed
$r$ along all even dimensions,
\[
 \log_2 b_r^{\ta}(X_v)=nH_2(1/(2r))+O_r(\log n).
\]
For every odd $k\ge3$ there is a number-field realization of $M_k$
for which $b_2^{\ta}((M_k)_v)=0$ on a set of density one.
\end{mainthm}

The existence assertion uses the specialization results of Serre
and Noot and the independence theorem of Pink as recorded by
Lombardo \cite[Proposition 2.11 and Theorems 2.12--2.13]{Lom}.
For a prescribed Hodge generic number-field point in these families
one can instead apply the Mumford--Tate equality of OpenAI
\cite[Theorem 1.1]{Omt}. The theorem on divisors in positive
characteristic of OpenAI \cite[Theorem 1.1]{Odiv} concerns the
algebraic realization of invariant classes. Here the inputs are the
invariant spaces themselves. None of the bounds requires that all
their elements be algebraic.

The next assertion describes the finite-field problem even at a
place where the Frobenius torus drops in rank. We normalize a
Frobenius root by dividing it by the positive square root of the
field size and work modulo roots of unity. Its label is the function
$2\,\mathrm{slope}-1$ on the primes over $p$ of a Galois splitting
field $P$. We may enlarge $P$ to a CM field. Write $\Gamma$ for
its Galois group and $\Delta$ for the stabilizer of a prime $w$
over $p$.

\begin{mainthm}[Finite orbit formula]\label{thm:finite}
Let $A/\overline{\F}_p$ be an abelian variety and $r\ge2$.
It suffices to consider auxiliary labels in the original field $P$.
For a nonzero orbit $O$ of rational functions on $\Gamma/\Delta$
with values in $[-1,1]$ changing sign under complex conjugation,
its cost is
\begin{equation}\label{eq:localprice}
 c(O)=\frac{|O|}{2}
 \lcm_{J\in\Delta\backslash O}
 \den\left(\sum_{y\in J}\frac{1+y(w)}2\right).
\end{equation}
The zero label costs one. Original labels are free. The minimum
total cost subject to the integral relation test of
Proposition~\ref{prop:orbit} is $b_r^{\ta}(A)$. The search is finite
with the bound \eqref{eq:univ}.
\end{mainthm}

Our earlier work \cite{Huang} considered explicit products over
finite fields and their CM counterparts. The new point in
\eqref{eq:localprice} is that the local decomposition group can be
nontrivial. This is essential for relating a bound over a splitting
field to a bound at a given good place.

The proof proceeds in two stages. Sections~\ref{sec:model}--\ref{sec:count}
give the threshold and the complex upper bound.
Sections~\ref{sec:middle}--\ref{sec:signatures} compute costs by
retaining the integral scalar relations. We then pass to Frobenius
labels in \S\ref{sec:orbits}. The last sections prove the remaining
growth and reduction assertions.

\section{Tensors and their stabilizers}\label{sec:model}

\subsection{The category of operations}

We ignore Tate twists in the notation for duals, using the
polarization to turn a dual slot back into a slot of degree one.
For $A/\C$ let
\[
 \mathcal I_{2t}(A)=
 \Hom_{\rm HS}\bigl(\Q(0),V^{\otimes 2t}(t)\bigr).
\]
For a variety over $\overline{\F}_p$ choose a finite field of
definition and a prime $\ell\ne p$. Use $V=H^1_{\rm et}(A,\Q_\ell)$
and take the union of fixed spaces of positive powers of geometric
Frobenius in $V^{\otimes 2t}(t)$. This definition is unchanged on
extending the finite field. In either setting the input is the
whole space $\mathcal I_{2t}(A\times B)$ for each $1\le t\le r$.

\begin{defn}\label{def:cost}
Form the smallest system of vector spaces containing these inputs
and the scalar field, closed under tensor product, permutation of
positions and contraction of two positions by the polarization.
Use a product polarization and project outputs to $V^{\otimes 2t}$.
The pair $(A,B)$ is \emph{sufficient at $r$} if the outputs equal
$\mathcal I_{2t}(A)$ for every $t$. Put
\[
 b_r(A)=\min\{\dim B:(A,B)\text{ is sufficient at }r\}.
\]
The zero variety is allowed, and the minimum of the empty set is
infinite.
\end{defn}

To see the equivalence with the cohomological formulation, take one
$H^1$ from each of $2t$ different copies. This realizes an ordered
tensor as a K\"unneth summand. Conversely, every K\"unneth summand
of the cohomology of a power is a tensor product of exterior powers
of $H^1$. Antisymmetrization splits each such exterior power in
characteristic zero. Cup product is exterior multiplication in
these coordinates. Pullback along a homomorphism acts through the
induced maps on $H^1$, whose graphs after dualization are two-slot
inputs. Poincar\'e duality expresses pushforward by transposing
pullback. The volume used in duality is a scalar multiple of a
power of the polarization. These identifications also show that
the choice of polarization and replacement by isogenous varieties
do not affect the minimum.

Extension of the coefficient field commutes with the construction.
Indeed, a generated space is the sum of the images of finite
contraction diagrams. Each diagram is a multilinear map and each
output degree has finite dimension. One may therefore use individual
absolute isotypic components and their projections even when the
components have no rational forms of their own.

\subsection{Two-slot inputs}

The Hodge group $G$ is the smallest rational algebraic subgroup of
$\Sp(V)$ containing the Hodge circle. It is connected and reductive.
Its complex invariants are the complexifications of the Hodge
spaces. We use the full group
\[
 L=Z_{\Sp(V)}(\End_{\rm HS} V).
\]
The component group in this definition will be necessary.

\begin{lem}[Jiang's stabilizer lemma]\label{lem:stabilizer}
On a polarized weight-one structure $W$, take finitely many rational
Hodge tensors including the inverse polarization and a basis of the
Hodge endomorphisms in two-slot form. Their tensor and contraction
closure consists precisely of the invariants of their common
stabilizer in $\Sp(W)$.
\end{lem}

\begin{proof}
We recall the argument of \cite[Lemma 2.1]{J}. On $W_\C$
let $I$ be the Weil operator. The antilinear operator $v\mapsto
I\bar v$ squares to $-1$ and induces a real structure on even
tensor powers. The markings, assembled into a tuple $a$, are real
for this structure. The symplectic transformations commuting with
the antilinear operator form a compact real form $K_c$ of the
symplectic group, by positivity of the polarization.

For a stabilizer invariant $w$, the rule $ka\mapsto kw$ on the
compact orbit is well defined. Approximate this map uniformly by
polynomials in real coordinates on the even tensor space. Extend
the polynomials complex linearly in the coordinates and average
equivariantly over $K_c$. By Zariski density the resulting polynomial
maps are symplectically equivariant. Their values at $a$ approximate
$w$ and form a linear subspace of a finite-dimensional space, hence
contain $w$. Polarizing each homogeneous piece reduces the assertion
to the symplectic first fundamental theorem \cite{Weyl}. Odd invariants
vanish since $-1$ fixes all inputs. Descent follows by extension of
scalars.
\end{proof}

We apply the lemma on $H^1(A\times B)$, including the projectors
to both factors. If the stabilizer on the $A$-factor fixes the
desired invariant spaces pointwise, sufficiency follows. Conversely,
any transformation fixing the inputs also fixes all contracted
outputs. This last direction will frequently be used for
transformations defined only over an algebraic closure.

\begin{prop}\label{prop:two}
In the two settings of Definition~\ref{def:cost}, a finite $b_1$
is zero. In the complex case this happens precisely when $G=L$.
\end{prop}
\begin{proof}
A diagram built from two-slot tensors is a union of paths and
closed cycles. A path with its ends on $A$ composes to an invariant
two-slot tensor on $A$. A closed cycle is a scalar. This eliminates
all auxiliary positions. In the complex case the two-slot
stabilizer is $L$. The pointwise stabilizer of all Hodge tensors
inside $\Sp(V)$ is $G$ by tensor reconstruction
\cite[\S2]{DM}, since the polarization identifies the dual and
the odd invariant spaces vanish. Apply Lemma~\ref{lem:stabilizer}.
\end{proof}

\subsection{An integral precaution}\label{sec:integral}

Suppose that absolute slots have labels in a finite set $I$ with
duality $\alpha\mapsto\alpha^*$. Let $e_\alpha$ denote the standard
generators of $\Z^I$. For a word of labels write $u$ for its
nonnegative count vector. If all inputs split into components with
counts in a lattice $D\subset\Z^I$ containing the pair counts
$e_\alpha+e_{\alpha^*}$, every character
\[
 \Z^I/D\longrightarrow\C^\times
\]
acts by slot scalars preserving the pairing and the inputs.
Characters separate all elements of a finitely generated abelian
group, including torsion. The same observation holds over any
algebraically closed field of characteristic zero. Thus a necessary
count condition is membership in $D$ itself.

Here is the useful converse for one-dimensional characters, with
arbitrary multiplicities. Suppose a torus acts by distinct characters
indexed by $I$ and opposite weights pair perfectly. If the count
of a desired invariant word is in the lattice generated by the
available invariant words and pairs, one can produce the entire
weight component. Replace every subtracted word by its dual.
The resulting nonnegative sum of words differs from the desired
word by a nonnegative sum of pairs. Choose the excess positions in
dual vectors pairing to one, then contract. At a self-opposite
weight this uses two positions each time. All surviving positions
can be specified independently. This proves the assertion and also
explains why ignoring a relation of order two can give an incorrect
price.

\section{The obstructions at a complex fiber}\label{sec:threshold}

We give the data for Theorem~\ref{thm:threshold} and prove necessity.
The argument distinguishes the characters of the connected center
from those of the finite centers of the simply connected factors.

\subsection{The circle and its conjugates}

Use a splitting field in $\C$ and write
\begin{equation}\label{eq:blocks}
 V_\C=\bigoplus_{\alpha\in I}U_\alpha\otimes M_\alpha,\qquad
 \Lie(G^{\der})_\C=\bigoplus_{j\in J}\fs_j,\qquad
 U_\alpha|_{\der}=\bigotimes_{j\in I_\alpha} R_{\alpha j}.
\end{equation}
Here $I$ indexes inequivalent absolute irreducibles, including
duals, $M_\alpha$ is a multiplicity space and the $R_{\alpha j}$
are nontrivial irreducibles on the simply connected covers. Let
$\chi_\alpha$ be the character of $Z^0(G)$ on $U_\alpha$. Set
\begin{equation}\label{eq:center}
 K_0=\ker\left(\Z^I\longrightarrow X^*(Z^0(G)),\
                         e_\alpha\longmapsto\chi_\alpha\right).
\end{equation}
Write $u$ for the infinitesimal generator of the circle, $Y=u/(2i)$
and $Y_j$ for its projection to $\fs_j$. The eigenvalues of $Y$ on
$V$ are $\pm1/2$. An ideal is active if $Y_j\ne0$. All tests on a
label include its transports throughout its Galois orbit. A
transported label is evaluated on the actual circle component at
the destination.

\begin{lem}[Width]\label{lem:width}
For any auxiliary abelian variety there is a unique lift of each
$\fs_j$ as a simple ideal of the joint derived Lie algebra mapping
isomorphically onto it. Every nontrivial label on such a lift is
minuscule and has spectral width at most one at each conjugate.
On any absolute irreducible at most one ideal in its support is
active at a given embedding.
\end{lem}
\begin{proof}
Projection onto the original Hodge group is surjective by its
definition using the circle. The images of different simple
ideals commute, giving the unique lift. Widths add under tensor
products. The root spaces in $\End(V)$ give only the values
$0,\pm1$ on $Y$. Each orbit of ideals has an active place, since
otherwise the circle would have trivial projection to a nonzero
rational adjoint quotient.

For completeness, take a nontrivial irreducible at an active place.
Its width is positive. Its weights differ by roots, so that width
is one. The Weyl translates of the nonzero circle component span
the Cartan space of the simple ideal. For each root, a translate
therefore gives it a nonzero value, of absolute value one. The
weights are Weyl invariant. A root string of length greater than
two would give width at least two at this translate. Thus every
root string has at most two weights, the minuscule condition.
Transport of the representation proves the statement at every
place. This is the width argument of \cite[Lemma 2.2]{J}.
\end{proof}

In type $A_{n-1}$ the two standard eigenvalues at an active place
are $q/n$ and $-p/n$, of multiplicities $p$ and $q=n-p$. This follows
from trace zero and the root values. On $\bigwedge^a$ of the
standard representation the width is
\begin{equation}\label{eq:width}
 \min(a,p)-\max(0,a-q)=\min(a,n-a,p,q).
\end{equation}
Indeed an $a$-subset selects between $\max(0,a-q)$ and $\min(a,p)$
high positions. A restricted ideal, as defined in the introduction,
therefore permits only the standard and its dual on every enlargement.
Choose an orientation of its standard label and define $a_j(e_\alpha)$
to be $1,-1,0$ according as the standard, dual or trivial label occurs.

In types $B_l$ and $C_l$ the only minuscule labels are the spin
and the standard label respectively. In type $D_l$ they are the
vector and two half-spin labels. The roots $\pm e_i\pm e_j$ imply
that the nonzero circle component has either one coordinate of
absolute value one and the others zero, or all coordinates of
absolute value $1/2$. In the first case the vector width is two.
In the second case a half-spin width is at least
$(l-2)/2$ rounded up when $l\ge5$, by considering signs of prescribed
parity. At $l=4$ exactly two of the three labels pass at each
active place. We use the usual low-rank identifications. There
are no further types in weight one. For instance the minuscule
weights of $E_6,E_7$ have widths two and three at the possible
active nodes, respectively, as one sees by pairing the highest and
lowest weights with the fundamental coweights. See also the
classification in \cite[\S10]{Milne}.

\subsection{Two numerical tests}

Let $\mathcal D$ consist of the $D_l$ ideals with $l\ge5$ carrying
a vector label, together with the $D_4$ ideals carrying a single
label for which neither other label passes the full orbit width
test. In the latter case use triality to name the original label
the vector. For a restricted ideal put
$H_j=\max_{\rm active\ conjugates}\max(p,q)$. Define
\begin{equation}\label{eq:thresholddata}
 d_D=\max_{j\in\mathcal D}l_j,\qquad
 d_A=\max_{\substack{j\ {\rm restricted}\\a_j(K_0)\ne0}}H_j .
\end{equation}
Both empty maxima are zero. Reversing an orientation changes a sign
and preserves the test. The nonzero-image test in \eqref{eq:thresholddata} can be done
over $\Q$ by checking whether $a_j$ lies outside the row space
of the central character matrix.

\begin{lem}[Determinant demand]\label{lem:demand}
A restricted ideal occurs with unequal numbers of standard and dual
positions in some invariant component on a power of $A$ if and only
if $a_j(K_0)\ne0$.
\end{lem}
\begin{proof}
The count of a nonzero component belongs to $K_0$. In the other
direction, replace each negative coefficient of a witness in $K_0$
by the corresponding positive number of copies of the dual. This
preserves the central sum and the signed count. Multiply all
counts by $2\lcm_\alpha\dim U_\alpha$. Each block now admits a
partition into groups of size $\dim U_\alpha$. Alternate over the
whole block in each group. The resulting determinant lines are
trivial on the derived group, and their product is trivial on the
connected center. These subgroups generate $G$. The positions can
be taken on distinct copies of $A$.
\end{proof}

\begin{prop}\label{prop:necessary}
If $G\ne L$, then $R(A)\ge\max(2,d_D,d_A)$.
\end{prop}
\begin{proof}
The bound two follows from Proposition~\ref{prop:two}. On a lifted
ideal from $\mathcal D$ all nontrivial labels are vector labels.
A reflection on that vector factor, acting identically on the
other factors, preserves the polarization. Below $2l_j$ positions
the orthogonal first fundamental theorem says that it fixes every
invariant. It negates the volume in $2l_j$ vector positions. This
volume actually occurs in the original target, by taking $l_j$
copies of a block carrying the vector and $l_j$ copies of its dual
and pairing every other factor. This is Jiang's reflection argument
\cite[Proposition 2.3]{J}.

For the unbalanced signature argument compare Jiang's minimum-degree
calculation for effective twists \cite{JC}. For a restricted ideal act by $z,z^{-1},1$ on standard, dual and
trivial positions for its lift. Suppose an invariant component has
$P_+$ standard and $P_-$ dual positions. The center of $\SL_n$
implies $P_+-P_-=kn$. At an active place the residual operator
$Y-Y_j$ on a standard position is scalar with value
\[
 c_1=p/n-1/2 .
\]
Indeed the derived component already has width one. The dual has
the opposite shift. On a trivial position the residual operator
has eigenvalues $\pm1/2$. An invariant is killed by both $Y$ and
$Y_j$. To cancel the shift $knc_1$ it thus needs at least
$|k||p-q|$ trivial positions. A component can be transported to
each conjugate place, since the spaces of invariants and the
isotypic decompositions are defined over a splitting field. Its
signed count is preserved up to sign. Consequently the number of
positions is at least
\[
 |k|\bigl(n+\max_{\rm active}|p-q|\bigr)=2|k|H_j.
\]
For $r<H_j$ every input is fixed by the scaling. If $a_j(K_0)\ne0$,
Lemma~\ref{lem:demand} gives a target moved by it. This proves the
last bound.
\end{proof}

\section{Weight-one representations over a splitting field}\label{sec:descent}

The role of a splitting field is to make the individual tensor
operations available. Its degree can be much larger than any of
the dimensions we wish to charge. In this section we separate the
dimension of an absolute representation, its orbit of Hodge data
and the multiplicity needed for descent.

\subsection{Shifted representations}

Choose a rational maximal torus $T\subset G$ compact at infinity.
Such a torus exists because the centralizer of the Hodge circle
in $G(\R)$ is compact and contains a real maximal torus. In more
detail, the conjugation map from the real group times the regular
elements of the Lie algebra of that torus to $\Lie G_\R$ is
submersive at a regular element. Its open image contains a rational
element. The connected centralizer of that element supplies $T$.
After real conjugation we may read the circle in $T$. This device
records spectra. All Hodge structures and intertwiners below use
the original circle.

On $X^*(T)$ complex conjugation is $-1$. It is central in the
faithful Galois action on this lattice, so the splitting field is
Galois CM. A reductive group with split maximal torus is split.
We take a finite Galois CM field $P$ splitting the representations,
and enlarge it by an imaginary quadratic field if needed. Put
$\Gamma=\Gal(P/\Q)$ and write $\iota$ for complex conjugation.

Let $U$ be an absolutely irreducible representation of the derived
Lie algebra over $P$, allowing the trivial representation. Write
$U^\sigma$ for the transported representation in the $\sigma$-block
of the restriction of scalars. A shift is a table $c:\Gamma\to\Q$
such that
\begin{equation}\label{eq:shift}
 c(\iota\sigma)=-c(\sigma),\qquad
 \operatorname{Spec}\bigl(U^\sigma(Y^{\der})+c(\sigma)\bigr)
                         \subset\{-1/2,1/2\}.
\end{equation}
Here $U^\sigma(X)$ denotes the infinitesimal action of $X$.
At a place of positive width the shift is unique. At a place of
zero width the derived operator is zero and either half-sign is
possible. A formal letter $[U,c]$ means the absolute space at the
identity embedding together with this whole table. In the trivial
case we call it a CM line and write $L_c$.

\begin{lem}[Weight-one realization]\label{lem:realize}
The restriction of scalars with the Weil operator whose
$\sigma$-component is $U^\sigma(u^{\der})+2i c(\sigma)$ is a
polarizable rational Hodge structure of weight one. A $P$-linear
derived intertwiner of tensor products of letters gives a Hodge
map, up to the indicated Tate twist, if on the two sides the total
shifts agree at every embedding.
\end{lem}
\begin{proof}
We recall the construction of Jiang \cite[Lemma 3.1]{J}.
The displayed operator $I_U$ is real by the opposite shifts and
squares to $-1$. The original Weil operator induces a Cartan
involution $\theta$ of the real derived Lie algebra by conjugation.
Write its eigenspaces as $\mathfrak k,\mathfrak p$ with eigenvalues
$1,-1$. Average a Hermitian form over the compact group for the
compact real form $\mathfrak k+i\mathfrak p$ and over the commuting
unit circles of the coefficient algebra. Its real part $b$ has
\[
 U(X)^*=-U(\theta X),\qquad a^*=\bar a\quad(a\in P).
\]
In these identities the representation acts on the restriction of
scalars. The operator $I_U$ is skew-adjoint and implements $\theta$,
as follows by exponentiating the circle operator through $\pi/2$.
Thus $-b(I_U x,y)$ is alternating, invariant under the derived
algebra and has conjugation as adjoint on $P$. It is polarizing
with a consistent choice of sign.

The last two invariance conditions on alternating forms are rational
linear equations. They imply infinitesimal circle invariance, since
the shift operator acts by purely imaginary scalars on the coefficient
blocks. Rational solutions approximate the given real one while
preserving positivity. A lattice now yields an abelian variety up
to isogeny. For the assertion about maps, the operator on a tensor
product is the sum of the operators on its positions. Equality of
the shifts and derived equivariance suffice. Tensor products over $P$
can be cut out over $\Q$ by the separability idempotent.
\end{proof}

When a letter comes from $V$, no auxiliary dimension is needed to
retain just one of its absolute blocks. Tensoring $V$ by the
coefficient field with trivial Hodge structure gives copies of $V$.
The isotypic projections and matrix units are available over $P$
from the commutant. In particular a rational construction specifying
one tensor component can be read on that component after extending
scalars.

\subsection{A dimension bound independent of the splitting degree}

For $\sigma\in\Gamma$ attach to the absolute summand $U^\sigma$
the translated table $c^\sigma(\tau)=c(\tau\sigma)$. Two summands
have the same type if the derived representations are isomorphic
and the translated tables agree as functions. Let $e$ be the
number of types and $d=\dim_P U$.

\begin{lem}[Rational compression]\label{lem:compress}
There is a polarizable rational structure of rank $edm$ with
$m\mid d$ such that the structure of Lemma~\ref{lem:realize} is a
direct sum of copies of it. In particular an abelian variety of
dimension at most $ed^2/2$ suffices to supply every letter in the
orbit, with unrestricted repetitions.
\end{lem}
\begin{proof}
Set $W=\operatorname{Res}_{P/\Q}U$ as a rational vector space.
On $W_P$ let $D_c$ multiply the $\sigma$-summand by $c(\sigma)$.
Generate a unital associative algebra over $P$ by the image of
the rational derived Lie algebra and the Galois conjugates of $D_c$.
Galois conjugation permutes the embeddings by left multiplication.
The joint eigenvalue lists of the diagonal generators thus separate
precisely the distinct translated tables. Their spectral idempotents
are obtained by polynomial interpolation over $P$.

Within an idempotent, absolutely irreducible derived representations
give full matrix algebras by the density theorem. Two nonisomorphic
ones have distinct annihilator ideals in the enveloping algebra.
These ideals are maximal two-sided ideals, hence pairwise comaximal.
It follows that the generated algebra over $P$ is
\[
 \prod_{\text{types}} M_d(P),
\]
with identical actions on repeated copies of a type after identification.
The algebra is Galois stable, so descends to an algebra $\mathcal A$
over $\Q$. The transitive action on the types shows that $\mathcal A$
is simple. Its center has degree $e$ and its degree over the center
is $d$. By Artin--Wedderburn it has the form $M_{d/m}(D)$ with
$D$ a central division algebra of degree $m$. A simple left module
has rational dimension $e(d/m)m^2=edm$. This argument keeps the
Schur index, even for a self-dual label.

The circle operator belongs to $\mathcal A_\C$, since its derived
part is in the complex span of the rational Lie algebra and the
remaining part is $2iD_c$. Every simple rational summand of $W$
is therefore a Hodge substructure. The restriction of a polarization
to such a summand is nondegenerate by positivity. The algebra has
only one simple left module up to isomorphism, and its module
isomorphisms commute with the circle. Thus all copies can be supplied
by powers of one abelian variety. This also transports intertwiners
originally specified on a larger sum of copies.
\end{proof}

For a line the index is one. For a large exterior power the square
in the coarse estimate $ed^2$ could still be costly. We give a
separate construction for precisely that case in
\S\ref{sec:count}.

\subsection{Recording the circle by signs}\label{sec:signs}

Write $\mu$ for the cocharacter giving twice the operator $Y$ in
the chosen compact torus. In $V$ its pairings with the weights are
$1,-1$. There are no zero weights. Choose one weight $\lambda_i$
from each opposite pair of distinct weights, $1\le i\le a$, so
$a\le g$. These weights span $X^*(T)_\Q$ by faithfulness. The
vector
\begin{equation}\label{eq:signs}
 v(\sigma)=
  \big(\langle\lambda_i,\sigma^{-1}\mu\rangle\big)_{1\le i\le a}
       \in\{-1,1\}^a
\end{equation}
therefore determines $\sigma^{-1}\mu$. Right translation of $\sigma$
acts by a signed permutation of these coordinates. This statement
uses the weights of the original variety only.

Choose a reference sign $\eta:\Gamma\to\{\pm1\}$ by restriction to
an imaginary quadratic subfield. It is a character with
$\eta(\iota)=-1$. At a place of zero width we shall use $\eta/2$
or its negative, with a fixed choice for each letter. All spectra
of transported labels are obtained by evaluating their weights
on $\sigma^{-1}\mu/2$. Thus activity and the forced shifts are
functions of \eqref{eq:signs}. At the original blocks the central
shifts have the same property, being averages of the weights on
the block. The reference sign supplies the only additional bit.
These observations will control the Galois closure of all the
constructions that follow.

\section{Generating the complex invariants}\label{sec:generation}

We now supply a finite collection of letters that works at
$r=\max(2,d_D,d_A)$. Throughout this section a map with $a$ incoming
and $b$ outgoing letters uses $a+b$ positions, by dualizing the
incoming letters. We display CM lines explicitly to keep this count
unchanged under composition.

\subsection{Separating the simple ideals}

For two allowed shifts on the same label there is an isomorphism
\begin{equation}\label{eq:swap}
 [U,c]\otimes L_s \simeq [U,c']\otimes L_t,\qquad t-s=c-c'.
\end{equation}
The difference is $0$ or $\pm1$. Where it is zero take both
half-signs equal to $\eta/2$. Elsewhere the required pair is
unique. These choices are opposite at conjugate places. By
Lemma~\ref{lem:realize} the isomorphism is a four-slot tensor.
All lines appearing on the uncontracted side are retained.

First change each original nontrivial block so that its shift is
$\eta/2$ where its entire support is inactive. For a nonempty
subset of its support take the restricted tensor of labels, with
the forced shift if active and $\eta/2$ otherwise. For a partition
of the support into two nonempty sets there is then a four-position
isomorphism
\begin{equation}\label{eq:factor}
 [U,c]\otimes L_{\eta/2}
          \simeq [U_1,c_1]\otimes[U_2,c_2].
\end{equation}
At most one part is active. At a place where neither is active
both shifts equal $\eta/2$. This proves the equality of the total
shifts at every place. Iteration separates all the ideals. Subsequent
applications of \eqref{eq:swap} allow us to use opposite shifts
when pairing dual labels.

Fix a tuple of original absolute blocks on which a nonzero
invariant exists. After the separation, we construct a nonzero
invariant functional for each ideal on its own list of positions,
with the requisite CM lines. The finite center of its simply
connected group acts trivially on the tuple.

\subsection{Determinants, exterior powers and spinors}

For a self-dual minuscule label with a nontrivial character of
order two, an even number of occurrences can be paired. The only
case with two different such labels on one ideal is even type $D$,
including triality. Two distinct nontrivial characters of its
center $(\Z/2)^2$ are independent. The parity test thus works
separately for each. A third label cannot pass at an active place.

On a restricted $A_{n-1}$ ideal first pair opposite positions.
Any remainder consists of groups of $n$ standard labels, or
groups of $n$ dual labels. If there is a remainder,
Lemma~\ref{lem:demand} ensures that this ideal contributes to
$d_A$. Put
\[
 h=2H_j-n=\max_{\rm active}|p-q|.
\]
At an active place the total shift of one determinant is
$\pm(p-q)/2$. At an inactive place choose the shifts on its $n$
positions to be as balanced as possible, taking the first
$\lfloor n/2\rfloor$ signs equal to $\eta$ and the others opposite.
The total shift is then $0$ or $\pm1/2$. Everywhere its negative
is a sum of $h$ half-signs, since $h\equiv n\bmod 2$. More
explicitly, if the required doubled sum is $b$, use the sign $\eta$
on the first $(h+\eta b)/2$ lines and $-\eta$ on the others.
This rule commutes with complex conjugation. The determinant with
these lines is a single input of length
\begin{equation}\label{eq:detlength}
 n+h=2H_j\le2r .
\end{equation}

On an unrestricted ideal of type $A$ all exterior powers are
available. With $U$ standard, write $U_a=\bigwedge^a U$. At an
active place with one high position the shift is $c_a=a/n-1/2$.
With one low position take its negative. At inactive places use
the reference half-sign. For $2\le a\le n-1$ the multiplication
and its split inclusion have the form
\begin{equation}\label{eq:wedge}
 [U_{a-1},c_{a-1}]\otimes[U,c_1]
  \longrightarrow [U_a,c_a]\otimes L_s,\qquad
 s=c_{a-1}+c_1-c_a .
\end{equation}
The rightmost table has entries $\pm1/2$. The last step to a
determinant uses the pairing of $U_{n-1}$ with $U$, after changing
inactive signs if necessary.

There is a nonvanishing issue in replacing all the exterior powers
by standard positions. The original list admits a nonzero invariant
functional. Its inclusion in a tensor power of the standard
representation splits equivariantly, so the functional extends to
that tensor power. The first fundamental theorem for $\SL_n$
expresses the extension as a linear combination of permuted products
of determinants. At least one product has nonzero restriction.
Choose that permutation before applying \eqref{eq:wedge}. This is
why no assertion about a prescribed consecutive grouping of the
positions is needed.

In odd type $D_l$ the two half-spin representations $S^+,S^-$
are dual, and their central characters generate the group of order
four in opposite directions. Pair opposite chiralities first. The
remaining positions group into fours. Clifford multiplication
gives a nonzero map
\[
 V_{\rm vec}\otimes S^+\longrightarrow S^-\simeq(S^+)\dual .
\]
The corresponding map $S^+\otimes S^+\to V_{\rm vec}$ is surjective
by irreducibility. Pair its outputs from two copies. The composite
is a nonzero invariant on four positive spinors. The negative case
is identical. At active places the shift is zero, and at inactive
places choose two signs of either kind. Only the composite is an
input, so the vector representation need not have a weight-one
realization here.

Each operation conserves the sum of shifts when duals change sign.
The original tuple has total shift zero at every embedding, since
its connected central character is trivial. The remaining CM lines,
all moved to the same side, consequently have pointwise sum zero.
Section~\ref{sec:count} gives an integral four-slot elimination of
these lines. At each chosen embedding the line spaces are
one-dimensional, so their elimination preserves the nonzero
functional constructed on the tuple.

\subsection{Eliminating the normalizer}\label{sec:normal}

We justify why one nonzero functional on each tuple suffices.
The following argument uses Jiang's four-slot markings
\cite[proof of Theorem 1.1]{J}. The two-slot inputs force the
stabilizer to preserve the isotypic decomposition and to act
trivially on the multiplicity spaces in \eqref{eq:blocks}. For
each simple ideal use the trace projection
\[
 p_j:\End(V_\C)\longrightarrow\fs_j\subset\End(V_\C).
\]
The trace form on the ideal is nondegenerate. The projection is
equivariant since $G$ is connected, and is a four-slot tensor.
Hence a stabilizer element normalizes each individual ideal.

A diagram automorphism of type $A_{n-1}$ for $n>2$ exchanges
the standard with the dual. It is excluded by any nonmiddle
label. If there are only middle labels, \eqref{eq:width} permits
the standard representation at every conjugate place. Supply
that representation with its shifts. The graph of the same Lie
action on the added representation $W$ is a four-slot map
\begin{equation}\label{eq:mark}
 \End V\longrightarrow\End W,\qquad
 X\longmapsto \rho\left(\sum_{j\in\mathcal O} p_j(X)\right),
\end{equation}
where $\mathcal O$ is the orbit of ideals concerned. It is Hodge
because shifts disappear under conjugation. The coefficient
idempotents keep the absolute summands separate. Thus an outer
action on the given ideal would have to preserve the added standard
label as well.

For $D_l$ with $l\ge5$ a half-spin label already forbids the
diagram involution, even when its dual is present, since both
blocks are individually preserved. In $D_4$ two labels exclude
triality. If only one label occurs, add a second when it passes
the width test and use \eqref{eq:mark}. The remaining possible
diagram involutions are precisely the reflections from $\mathcal D$.
Use the $2l_j$-slot volume with the other factors paired as in
Proposition~\ref{prop:necessary}. On this tensor block scalars
cancel between the block and its dual, and any other reflections
preserve the pairings. Hence each reflection is excluded individually.

After removal of an inner action of the derived group, the
transformation on $V_\C$ acts by a scalar on each $U_\alpha$.
It acts by one scalar on the entire space belonging to a given
tuple of blocks, regardless of the dimension of its invariant
space. Fixing a single nonzero invariant there forces that scalar
to be one. This proves sufficiency by Lemma~\ref{lem:stabilizer},
subject only to the line elimination and the finite dimension
count, to which we now turn.

\section{Counting rational dimensions}\label{sec:count}

\subsection{The collection of nontrivial labels}

We give the estimates with considerable room in the polynomial
factor. In counting a Galois-stable collection of types, the sum of
the orbit sizes is its cardinality. By Lemma~\ref{lem:compress}
we can thus charge at most $d^2/2$ per absolute type of dimension
$d$, counting conjugates exactly once.

There are at most $2g$ original blocks. If a block has $b$
nontrivial simple factors, $2^b\le2g$. Include all nonempty
subsets of each support, with the original forced shifts at active
places and either choice of uniform reference sign elsewhere.
Include the duals. This gives at most $16g^2$ types, each of
dimension at most $2g$. In particular the choices used at inactive
places in a determinant require only two tables per label. They
do not require a fresh table for each subset of embeddings.

The number of simple ideals is at most the rank of $\Sp_{2g}$,
hence at most $g$. The standard labels used in \eqref{eq:mark},
the extra triality labels and all the exterior powers on unrestricted
ideals add at most $20(g+1)^2$ types, since $n\le g+1$. Under
transport the exterior index either stays fixed or is changed to
$n-a$. Transport of $\eta$ changes only its overall sign. Thus
these counts include all conjugates. Apart from the exterior
powers the new dimensions are at most $2g+8$.

If $n\le g/2$, the square of any exterior dimension is at most
$4^n\le2^g$. For $g<24$ we can use $4^{g+1}$ throughout. The
remaining case requires a sharper treatment.

\begin{lem}\label{lem:large}
Suppose $g\ge24$ and an unrestricted $A_{n-1}$ ideal has $n>g/2$.
All its exterior labels needed above can be supplied at total
abelian dimension at most $2^n+1$.
\end{lem}
\begin{proof}
Since $\bin n2>2g$, only the standard and its dual occur in $V$.
They occupy at least $2n$ dimensions. The inequality $4n>2g$
excludes any extra multiplicity, any tensor factor of dimension
greater than one on either block, and any second ideal in the
orbit. The ideal is fixed and active. Complex conjugation acts
by $-1$ on the characters of the compact torus, interchanging
the two labels. Their sum descends to a rational summand $V_0$
whose commutant is an imaginary quadratic field $K'$.

Choose the embedding with one high position. The corresponding
$K'$-module $V_0$ has rank $n$. For a CM elliptic curve with
$K'$-structure $F=H^1(E',\Q)$ of type $(0,1)$ there, form
\begin{equation}\label{eq:KW}
 \bigwedge_{K'}^a V_0\otimes_{K'}(F\dual)^{\otimes_{K'}(a-1)}
           \qquad (1\le a<n).
\end{equation}
At this embedding a wedge selects zero or one high position.
The twist therefore makes the two types $(0,1)$ and $(1,0)$.
These polarizable structures have rational rank $2\bin na$ and
the unique required shifts. Tensoring with a larger coefficient
field to read the maps uses only copies. Summing the dimensions
and including $E'$ proves the claim.
\end{proof}

\subsection{One set of signs for all the CM lines}

We must include the original one-dimensional blocks, the reference
line, the two lines for each change of shift in \eqref{eq:swap},
the line in \eqref{eq:factor}, the exterior multiplication lines,
and the indexed determinant corrections in \eqref{eq:detlength}.
All their doubled shifts $f$ take values in $\{\pm1\}$ and are
odd under $\iota$. They are functions of $v(\sigma)$ and
$\eta(\sigma)$ from \eqref{eq:signs}. The list can be chosen closed
under conjugation and reversal of sign, of size at most
\begin{equation}\label{eq:linecount}
 M=2^{48}(g+1)^{10}.
\end{equation}
Indeed the original and added nontrivial types with both reference
choices number at most $64(g+1)^2$. A change of shift uses an
ordered pair of types. An exterior multiplication uses an ordered
triple. The determinant rule uses a label, an orientation and an
index at most $g+1$. Allowing a choice of the global reference
sign and both duals for all these recipes gives less than
\eqref{eq:linecount}. The formulas for the changes and corrections
are pointwise functions of those data. This last restriction is
important. Choosing arbitrary signs independently at all inactive
embeddings would not give the estimate.

Put $z(\sigma)=\eta(\sigma)v(\sigma)$ and let $\Omega$ be its
image in $\{\pm1\}^a$. The quotient $f/\eta$ depends only on $z$,
because simultaneous reversal of both signs reverses $f$. For
$S\subset\Omega$ write
\[
 F_S(\sigma)=\eta(\sigma)\bigl(1-2\,\one_S(z(\sigma))\bigr).
\]
A letter with this doubled shift is denoted by $[S]$. Let
$\mathcal S$ contain the subsets for the required lines, their
complements, $\varnothing$ and $\Omega$. Include as additional
lines all intersections of members of $\mathcal S$ with a set
defined by prescribing any subset of the coordinates of $z$.
Include their negatives. There are at most $2(2M+2)3^a$ lines.

\begin{lem}[Integral elimination]\label{lem:cylinder}
The collection just described is closed under conjugation. Every
pointwise zero sum of required signs can be contracted using only
the collection and tensors of length two or four.
\end{lem}
\begin{proof}
For $\gamma\in\Gamma$, the change $\sigma\mapsto\sigma\gamma$
sends $z$ to a signed permutation of its coordinates and multiplies
$\eta$ by the single sign $\eta(\gamma)$. A transported prescribed
coordinate set is again of the same kind. The transported $S$ is
one of the required sets or its complement. The possible overall
minus sign on an intersection is the reason for including negatives.

In the additive group of letters modulo the available short
relations, a disjoint decomposition $S=S_1\sqcup S_2$ gives
\begin{equation}\label{eq:splitline}
 [S]+[\varnothing]=[S_1]+[S_2],
\end{equation}
provided the four sets occur. This is a Hodge map by the identity
of the corresponding sign sums at every embedding. Split a required
set successively on the $a$ coordinates, using only the intersections
just introduced. The result is
\[
 [S]=[\varnothing]+\sum_{z\in S}
                \bigl([\{z\}]-[\varnothing]\bigr).
\]
For a word of $2t$ signs with pointwise sum zero, every point of
$\Omega$ belongs to exactly $t$ of its sets. The sum of the
expanded letters is therefore
$t([\varnothing]+[\Omega])=0$ by duality. This computation is
integral. Reversing a subtracted relation and contracting the
excess dual pairs, as in \S\ref{sec:integral}, gives the asserted
operations. Each relation may first be realized on the restriction
of scalars and then restricted to the chosen embedding.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:threshold}]
For $G\ne L$, Lemma~\ref{lem:cylinder} completes the construction
of \S\ref{sec:generation}. Lemma~\ref{lem:compress} charges at most
one half per absolute line. For clarity a bound for the total
dimension, including the nontrivial labels, is
\[
 (2M+2)3^g+
 64(g+1)^2\bigl((2g+8)^2+2^{g+26}\bigr)+g(2^{g+1}+1).
\]
Here $4^{g+1}\le 2^{g+26}$ for $g<24$ and
Lemma~\ref{lem:large} treats all remaining large exterior powers.
The displayed expression is smaller than \eqref{eq:univ}.
Propositions~\ref{prop:two} and \ref{prop:necessary} prove equality
in the threshold and cover $G=L$. This proves the complex upper
bound of Theorem~\ref{thm:growth}.
\end{proof}

\subsection{Checks on classical representations}

The following examples concern a semisimple Hodge group acting
by the specified representations. The assertions about infinite
cost below the threshold assume $G\ne L$. Multiplicity spaces are
allowed, with their full endomorphism algebras among the two-slot
inputs.
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Absolute representation & $R$ & $b_R$\\
\midrule
$\bigotimes_{i=1}^k\C^2$ for $A_1^k$, odd $k\ge3$ & 2 & 0\\
$B_l$ spin, $l\ge3$ & 2 & 0\\
$D_l$ half-spin and required duals, $l\ge5$ & 2 & 0\\
$D_l$ vector alone, $l\ge5$ & $l$ & 0\\
$D_4$ single label, both alternatives excluded & 4 & 0\\
\bottomrule
\end{tabular}
\end{center}
For the first row there is no diagram action after the Lie
projections, and the remaining symplectic scalar is in the image
of the center. More concretely, on four positions one may interchange
just the $i$th factors of two copies of the tensor product. Such
intertwiners generate independent pairings on every factor. The
fourth invariant space has dimension $2^k$, compared with three
for the ambient symplectic group. This calculation and the use
of operators on independent matchings are closely related to
Saller \cite[Proposition 3.1 and Theorem 4.8]{Saller}. The
classical Mumford fourfold has $k=3$. Its real form comes from
a quaternion algebra split at one real place. Taking all real
factors split would violate the width condition.

For a single spin label the remaining signs are central. In odd
type $D$ the four-spinor form reduces the scalar to a fourth root
of unity, precisely the image of the center. For the vector rows
the volume removes the last reflection. For $D_4$ a second
admissible label changes the answer. Suppose the original blocks
are single-ideal vectors on a transitive orbit of $d$ ideals,
all active, and exactly one other label passes throughout the orbit.
If its rational Schur multiplicity is $m$, then
\[
 b_2=b_3=4dm,\qquad b_4=0 .
\]
Indeed, without the second label the reflection survives through
six positions. Its orbit requires rank at least $8dm$ by rational
descent on the original semisimple Lie algebra. Conversely, its
shifts are zero everywhere, so a simple rational module of that
rank is polarizable by Lemmas~\ref{lem:realize}
and~\ref{lem:compress}. The action graph excludes the reflection.
The activity and orbit assumptions here avoid any extra sign choices
in the descent.

\section{A middle exterior power}\label{sec:middle}

We turn from finiteness to the least possible cost. The first
example detects an outer action invisible to every four-slot tensor
on the target itself.

\subsection{Unitary domains and rational forms}

Take $K=\Q(i)$ and $V=K^n$ with diagonal Hermitian form $h$ having
$p$ entries $1$ and $q$ entries $-1$, both positive multiplicities.
Fix an embedding of $K$. Assign type $(1,0)$ to a positive $p$-plane
and $(0,1)$ to its orthogonal complement. Use the conjugate types
at the other embedding. The trace of a purely imaginary multiple of
$h$, with the appropriate sign, gives a polarization. A lattice
defines an abelian $n$-fold up to isogeny.

At a Hodge generic point the derived group is the special unitary
group. Indeed, the Lie algebra generated by differences of the
circle conjugates is a nonzero ideal of $\mathfrak{su}(p,q)$.
The projection of the circle to the center is given by its trace
$p-q$. The generic group is generated by these conjugate circles,
since proper rational algebraic subgroups are countable and a
circle contained in such a subgroup throughout the domain would
give a smaller generated group. In particular on the standard
complex block $U$ and its dual the complex Hodge group acts as
$\SL_n$ when $p=q$, and as $\GL_n$ otherwise. For $n\ge3$ its
commutant over $\Q$ is $K$, so the variety is simple. On a product
of independent domains the same difference argument isolates
each derived factor. The center is the smallest rational torus
containing the simultaneous central projection of the circle.

Take $p=1$ and write $X_n$ for a generic point. Let $F=H^1(E,\Q)$
with the fixed $K$-embedding of type $(0,1)$. For $1\le j<n$ put
\begin{equation}\label{eq:letters}
 W_j=\bigwedge_K^j H^1(X_n,\Q)\otimes_K(F\dual)^{\otimes_K(j-1)} .
\end{equation}
These are the weight-one structures of \eqref{eq:KW}. Their
absolute labels are $j$ and $n-j$, with shifts
$c_j=j/n-1/2$ and $-c_j$. The labels $0,n$ denote the two lines
of $F$, with shifts $-1/2,1/2$. We use the same labels for
isomorphic representations in distinct powers. The exterior
cube and its twist in dimension six occur in Jiang's Gaussian
construction \cite{JG,JT}.

For $n=2k$ the shift of $W_k$ is zero. Fix a $K$-basis for the
twist and the standard volume. In the exterior basis the
conjugate-linear Hermitian star is
\[
 J e_I=\operatorname{sgn}(I,I^c)
          \left(\prod_{i\in I} h_{ii}\right)e_{I^c},\qquad
 J^2=(-1)^{k^2}\det h=(-1)^{k^2+2k-1}.
\]
It commutes with the special unitary group by invariance of the
form and volume, and with the circle because the shift vanishes.
For odd $k$ its $+1$ eigenspace over $\Q$ has complexification one
copy of $\bigwedge^k U$. The two rational eigenspaces are interchanged
by multiplication by $i$. The restricted polarization gives the
abelian variety $M_k$ of dimension $\tfrac12\bin{2k}k$. For even
$k$ the invariant pairing on the absolute middle label is symmetric.
Any symplectic realization must have even multiplicity there.

\subsection{A symmetry in four positions}

\begin{prop}\label{prop:middle}
For odd $k\ge3$, the first part of Theorem~\ref{thm:unitary} holds.
\end{prop}
\begin{proof}
Write $n=2k$ and $W=\bigwedge^k U$. The Hodge group is the image
of $\SL_n$ on $W$ by projection from the joint group of $X_n$
and $E$. Thus the rational commutant is $\Q$. The full symplectic
group has larger dimension, whence $b_1=\infty$.

The outer automorphism $\theta(X)=-X^t$ of $\slie_n$ is
implemented on $W$ by an intertwiner $T$ that can be scaled to
preserve its alternating form. The decomposition
\begin{equation}\label{eq:pieri}
 W\otimes W=\bigoplus_{a=0}^k
           \mathbb S_{(2^a,1^{2k-2a})}U
\end{equation}
is multiplicity free by Pieri's rule. On $\SL_n$ these summands
have pairwise distinct self-dual highest weights
$\omega_a+\omega_{n-a}$, with $a=0$ denoting the trivial weight.
Hence $T\otimes T$ preserves each projector. Under the symplectic
identification with endomorphisms of $W\otimes W$, these projectors
span all four-slot invariants. All are fixed by $T$.

If $\dim B<n$, the lifted $\slie_n$ ideal must act trivially on
$H^1(B)$. A standard label and its dual already require rank $2n$,
and every other nontrivial label has dimension at least
$\bin n2\ge2n$. In particular the half-dimensional middle
construction itself costs $\tfrac12\bin{2k}k>2k$ for $k\ge3$,
as follows at $k=3$ and then by taking successive ratios.
Every mixed invariant with at most four positions is now fixed
by $T\oplus1$, since the $W$ positions must separately be invariant
under this ideal.

Consider the trilinear form on $\slie_n$
\begin{equation}\label{eq:cubic}
 (X,Y,Z)\longmapsto\Tr_U(XYZ+XZY).
\end{equation}
It is nonzero on three copies of the diagonal matrix with entries
$1,1,-2,0,\ldots,0$. It changes sign under $\theta$. Pulling it
back along three copies of the trace projection from $\End W$
gives a six-position invariant moved by $T$. This proves $b_2\ge n$.

Adjoin $X_n$. The projection to the Lie algebra in $\End W$ and
its graph in $\End U$ use four positions. They exclude $\theta$
because the two standard blocks are distinguished by the $K$-action.
After an inner action only a symplectic scalar on $W$ remains.
Both signs belong to the image of $\SL_n$, as $k$ is odd.
This proves $b_2=n$. With six positions the form \eqref{eq:cubic}
itself excludes $\theta$ without any auxiliary variety, giving
$b_3=0$.
\end{proof}

\section{The cost of a determinant}\label{sec:price}

The preceding obstruction has order two. For $X_n\times E$ the
essential relation instead compares a determinant with a power of
a central character. We describe the exact minimum by a lattice
with at most $n+1$ rows.

\subsection{The one-factor minimum}

For $n\ge4$ choose a subset $S\subset\{2,\ldots,\lfloor n/2\rfloor\}$.
Let $I_S$ consist of $0,1$, the elements of $S$ and their reflections
under $j\mapsto n-j$, including the reflections of $0,1$. In
$\Z^{I_S}$ take the sublattice
\begin{equation}\label{eq:singlecolumns}
 D_{r,S}=\left\langle
     \sum_{\nu=1}^{2t} e_{j_\nu}\ \middle|\
     1\le t\le r,\ j_\nu\in I_S,\ \sum_{\nu=1}^{2t}j_\nu=nt
               \right\rangle .
\end{equation}
In particular the two-position columns identify a dual generator
with the negative of its partner. At a middle label they impose
$2e_{n/2}=0$ in the quotient. Set
\[
 C_j=\begin{cases}
        \tfrac12\bin nj& 2j=n\text{ and }j\text{ odd},\\
        \bin nj&\text{otherwise}.
       \end{cases}
\]

\begin{prop}\label{prop:single}
For $n\ge4$ and $r\ge2$,
\begin{equation}\label{eq:singleprice}
 f_{n,r}=\min\left\{\sum_{j\in S} C_j\ \middle|\
                  n e_1+(n-2)e_n\in D_{r,S}\right\}.
\end{equation}
In particular $f_{n,r}=0$ exactly when $r\ge n-1$. For $n\ge7$
and $\ceil{n/2}-1\le r<n-1$ one has $f_{n,r}=\bin n2$.
\end{prop}

\begin{proof}
For the lower bound use the lifted $\slie_n$ on an arbitrary
enlargement. A nontrivial absolute label is an exterior power by
Lemma~\ref{lem:width}. On its entire isotypic space the residual
circle operator, obtained by subtracting the simple component,
acts by the scalar $c_j$. In fact it commutes with the simple
action and the latter has already used the full width. On the
trivial part take the two eigenspaces of the residual operator,
labelled $0,n$. The polarization pairs only complementary labels.

Every nonzero component of a $2t$-position input has total residual
shift zero. This is precisely the index equation in
\eqref{eq:singlecolumns}. On the target the determinant together
with $n-2$ positive lines is invariant, since the center of the
joint group is the common one-dimensional torus with these shifts.
Its count must lie in $D_{r,S}$ by \S\ref{sec:integral}. Distinct
nonmiddle labels require their duals, and the middle multiplicities
are bounded below by the symmetry type of their form. Thus the
cost for the supplied labels is at least the sum in
\eqref{eq:singleprice}.

Conversely adjoin the $W_j$ of \eqref{eq:letters} for $j\in S$,
using the half-dimensional realization whenever possible. Each
column in \eqref{eq:singlecolumns} supports a nonzero invariant.
For the derived action treat $0$ as the empty exterior power and
$n$ as the top one. The tensor product contains the rectangle
$(t^n)$. Indeed, successively add a vertical strip of size $j_\nu$
to the shortest rows among $n$ rows, breaking ties from the top.
This always leaves a partition with row lengths differing by at
most one. At total size $nt$ they are all $t$. Pieri's rule proves
the assertion, and the sum of shifts is zero.

The Lie projections and action graphs of \S\ref{sec:normal}
identify the inner actions on all labels. There is no diagram
action because the standard block is present. After removal of
that common inner action the remaining scalars factor through
$\Z^{I_S}/D_{r,S}$. On the original product every invariant has
standard net count $kn$ by the finite center. The residual shift
forces positive line net count $k(n-2)$. Thus all original
invariants are fixed exactly when the stated membership holds.
The full set of labels is feasible by \eqref{eq:wedge}.

With only the original labels an input of nonzero net count
requires at least $2n-2$ positions. Adding label $2$ gives
$e_2+e_0=2e_1$ modulo the short columns. Use $\lfloor n/2\rfloor$
copies of label $2$, one copy of $1$ if $n$ is odd, and
$\ceil{n/2}-2$ copies of $n$. The resulting column has length
$2\ceil{n/2}-2$ and gives the desired relation. For $n\ge7$ the
least possible positive price is $\bin n2$. For the sole possible
discount this follows from $\tfrac12\bin{2j}j\ge\bin{2j}2$ at
$j=5$ and comparison of successive ratios.
\end{proof}

\subsection{The leading term}

\begin{prop}\label{prop:asymptotic}
Fix $r\ge2$ and put $s=\ceil{n/(r+1)}$. For all sufficiently
large $n$,
\[
 \bin ns\le f_{n,r}\le \bin ns+
                     \sum_{j=2}^{\ceil{s/2}}\bin nj .
\]
In particular $f_{n,r}/\bin ns\to1$.
\end{prop}
\begin{proof}
Suppose every available index has smaller distance to an endpoint
than $s$. Assign the value $j$ to the small index $j$ and $-j$ to
$n-j$. In a column of length $2t$ suppose there are $t+d$ small
indices, reversing all labels if necessary to take $d\ge0$.
The assigned sum is $nd$. For $d>0$ this would imply
\[
 nd\le(t+d)(s-1)<(t+d)n/(r+1)\le nd .
\]
Thus all columns have assigned sum zero. The required count has
assigned sum $n$. A label of smaller index at least $s$ must occur,
and for sufficiently large $n$ even the discounted middle price
is larger than $\bin ns$.

For the upper bound take $s$ and the indices $2$ through
$\ceil{s/2}$. Four-position columns express $e_j$ as
$j e_1-(j-1)e_0$ through the half range and then for $s$, by
splitting $s$ in two. Write $a=(r+1)s-n$, so $0\le a\le r$.
For large $n$ the column with $r+1$ copies of $s$, one of $n-a$
and $r-2$ of $n$ is available. It has sum $rn$. Substitution
gives the required count, including when $a=0$. The remaining
binomial sum is exponentially smaller than the leading term by
Stirling's formula.
\end{proof}

\section{Removing the elliptic factor}\label{sec:joint}

A shared central character can occur without a single CM factor
on the target. The issue is whether the mixed inputs already
transmit the relation between the different simple ideals.

\subsection{A joint integral criterion}

Let $\mathcal S_{n,r}$ be the set of all minimizing subsets in
\eqref{eq:singleprice}. Choose a multiset $S_1,\ldots,S_m$ in
$\mathcal S_{n,r}$ and put $I_i=I_{S_i}\setminus\{0,n\}$. In the
free group with basis $e_{ij}$ for $j\in I_i$ form the integral
column lattice $D$ of the arrays $u_{ij}\ge0$ satisfying
\begin{equation}\label{eq:jointcolumns}
 \sum_{i,j}u_{ij}=2t,\quad 1\le t\le r,\quad
 \sum_j j u_{ij}\equiv0\pmod n\ (\text{each }i),\quad
 \sum_{i,j}j u_{ij}=nt .
\end{equation}
The congruences are separate for the simple centers, while the
equality is common to all rows.

\begin{prop}\label{prop:joint}
The correction in Theorem~\ref{thm:unitary}(3) is zero if and
only if some such multiset satisfies
\begin{equation}\label{eq:jointtest}
 n e_{11}+ n e_{i,n-1}\in D\qquad(2\le i\le m).
\end{equation}
At $r=2$ it is always one.
\end{prop}
\begin{proof}
The derived group has $m$ independent factors, and the connected
center has one direction since all the circles project to the
same rational unitary center. In particular
$\det U_i\otimes\det U_j\dual$ is invariant. In any enlargement
no irreducible can carry two of the lifted nontrivial labels,
because both ideals are active. Charge the auxiliary dimensions
to the ideals on which they are nontrivial, taking half the rank
of each such subspace.

Project to a single ideal $i$ as in the lower bound of
Proposition~\ref{prop:single}. All positions on the other ideals
are labelled by their residual half-signs. The dual determinant
of a second factor has $n-1$ positive and one negative position.
After cancelling a pair it supplies exactly $n-2$ positive lines.
Thus each row must be feasible for the one-factor minimum. Its
cost is at least $f_{n,r}$. Conversely, adjoining one common $E$
and the optimal realizations on each row suffices. The resulting
determinant tensors with lines can be contracted along $E$ to give
all determinant ratios. Pairings and such ratios generate the
target by the first fundamental theorem in each row and the
common central character. This proves the two consecutive bounds.

At the lower endpoint there is no room for a nonzero auxiliary
summand trivial on all the original ideals. Such a summand would
be symplectic and cost at least one. Each row uses a minimizing
set, with no excess rank. On a nontrivial label the residual
operator is the forced scalar, irrespective of other structure
on the auxiliary. The finite centers and the total shift give
exactly the necessary restrictions \eqref{eq:jointcolumns}.
Characters of the quotient detect any failure of
\eqref{eq:jointtest} on an original determinant ratio.

For sufficiency use the optimal exterior constructions on the
individual rows. The rectangular Pieri argument applies in each
row, and total shift zero produces an invariant for every column.
After the common inner actions are removed, the short stabilizer
acts by scalars on the labels. On an original invariant the net
counts are multiples of $n$ whose sum is zero. These are generated
by the ratios in \eqref{eq:jointtest} modulo pairings. This proves
sufficiency, including possible order-two relations at the middle.

Finally at $r=2$ a mixed column has two positions on each of two
rows, and on each row they must have complementary indices. Every
single-row column has total shift zero in that row as well. Scaling
row $i$ by $z^{2j-n}$ on label $j$ fixes all these columns but
moves its determinant ratio. Thus one dimension is indispensable.
\end{proof}

\begin{ex}\label{ex:prices}
The table gives the complete correction for two factors in several
small cases. Here $S$ is an optimizer and the last column is the
cost on the product without the elliptic curve.
\begin{center}
\small
\begin{tabular}{@{}rrcrrr@{}}
\toprule
$n$ & $r$ & $S$ & $f_{n,r}$ & $\varepsilon_{n,r,2}$ & $b_r(Y)$\\
\midrule
5 &3& $\{2\}$     &10&0&20\\
6 &3& $\{3\}$     &10&1&21\\
6 &4& $\{3\}$     &10&0&20\\
8 &2& $\{2,3\}$   &84&1&169\\
16&2& $\{2,3,6\}$ &8,688&1&17,377\\
\bottomrule
\end{tabular}
\end{center}
For example at $n=6,r=3$ the middle letter has zero shift.
Each row containing label $1$ or $5$ must have net standard
count divisible by three. A nonzero count of absolute value three
already requires a fourth position in that row, so two such rows
cannot occur in six positions. At $r=4$, two rows of the form
$(1,1,1,3)$ and its dual can occur together. Doubling this
column and cancelling the middle pairs gives the ratio.
\end{ex}

\subsection{An asymmetric product}

Let the second factor be $X_3$ instead of another $X_n$. The
central weights on the determinants are proportional to $n-2$
and $1$, so the target includes
\begin{equation}\label{eq:partner}
 \det U_n\otimes(\det U_3\dual)^{\otimes(n-2)} .
\end{equation}
A dual three-dimensional determinant gives two positive and one
negative position in projection to the first ideal. It supplies
one net positive line. The same lower bound gives $f_{n,r}$.
One elliptic curve and an optimal one-row realization suffice,
because the three-dimensional determinant with a compensating
line is itself a four-position input. At $r=2$ the independent
row scaling used above still works if there is no trivial summand,
so the price is exactly $f_{n,2}+1$. The factors have endomorphism
field $K$ and their separate Hodge groups equal their full
centralizers. They are simple and non-CM. Taking $n=g-3$ and
applying Proposition~\ref{prop:asymptotic} proves the complex
lower bounds in Theorem~\ref{thm:growth} for every sufficiently
large $g$.

\section{Several active embeddings}\label{sec:signatures}

We describe a different source of large costs, this time on a
simple target. Fix a totally real field $F_0$ of degree $d$, an
imaginary quadratic field $K_0'$ and $K'=F_0K_0'$. Use one fixed
embedding of $K_0'$ to enumerate the $d$ pairs of embeddings of
$K'$. Choose signatures $(p_i,q_i)$ with $p_i+q_i=n$ and both
entries positive, with $\min(p_i,q_i)\ge2$ somewhere. A diagonal
Hermitian form with these signatures exists by weak approximation
on its diagonal entries.

At a generic point $X$ of the resulting product of unitary domains
the dimension is $dn$. The complex derived algebra is $\slie_n^d$
by independent variation of the positive planes. The connected
center is generated as a rational torus by the central projection
of the circle. Let $\delta_i$ be the table of circle exponents
of the $i$th determinant. Explicitly its entries are the transported
$p_i-q_i$ with a sign according to the embedding of $K_0'$. Thus
the lattice of relations among determinants is
\begin{equation}\label{eq:delta}
 \mathcal K=\{z\in\Z^d:\ \textstyle\sum_i z_i\delta_i=0\}.
\end{equation}
This follows by evaluating a character of the center on all
conjugates of the central cocharacter. The simple centers first
force each standard net count to be divisible by $n$. Conversely
the signed determinant products for \eqref{eq:delta} are invariant
and have even total length, by parity of the exponents. If
$\mathcal K=0$, pairings suffice. Otherwise every coordinate occurs
in some relation by transitivity.

Set $h=\max_i|p_i-q_i|$ and $H=(n+h)/2$. Assume $\mathcal K\ne0$.
Theorem~\ref{thm:threshold} gives $R=H$. If $h=0$, the individual
determinants are already inputs and $b_H=0$. At $h=1$ the following
argument determines exactly the additional task imposed by the
center.

\begin{prop}\label{prop:multiplace}
Suppose $n\ge5$ is odd and $h=1$. Let $C$ be the CM variety
obtained by taking each distinct character of the signed
determinants once, with the twist to weight one. Then
\[
 b_H(X)=\dim C+b_H(C).
\]
\end{prop}
\begin{proof}
The signed determinant lines, twisted by $(n-1)/2$, have types
$(1,0)$ and $(0,1)$. They form one orbit. Taking each character
once is possible over $\Q$ for a torus, or by
Lemma~\ref{lem:compress} with absolute dimension one. This defines
$C$ up to isogeny.

In an arbitrary enlargement, every nontrivial label on an original
ideal is standard or dual. It cannot occur together with any other
nontrivial factor in the same irreducible. Indeed, such a factor
has an active conjugate and the original orbit is active everywhere.
At every conjugate the shift is forced and agrees with the
corresponding original shift. An intertwiner from the matching
original block is therefore Hodge, by equality of the circle actions
at all embeddings. More explicitly, over the coefficient field
take a derived intertwiner and all its conjugates. These span a
Galois-stable space of Hodge maps, hence descend to rational maps.
The summands they cover can be supplied by powers of $X$. We may
discard them from an optimal auxiliary.

There remain only auxiliary positions trivial on the original
derived group. The bound $2H=n+1<2n$ implies that a short input
with nonzero original net count must contain a single determinant
and one external position. Such an input is needed by
\eqref{eq:delta}. In the joint Hodge group the external position
must contain the dual of the determinant character. All its
conjugates occur, so $C$ is an isogeny summand of the auxiliary.
Write the latter as $C\times B'$.

Take any element of the common short stabilizer on $C\times B'$.
It is scalar on each distinct character line of $C$. Choose a
scalar on each standard block of $X$ whose $n$th power is the
scalar on its corresponding determinant line in $C$, and take
the reciprocal on the dual. This extends the transformation to
one fixing every short input. Indeed the components with zero
original net counts use only original pairings and auxiliary
invariants, and the others have just been described. If generation
succeeds, all original determinant relations are fixed. Any
relation on the distinct signed characters of $C$ lifts to such
a relation by choosing a representative on $X$ for each sign.
Thus the stabilizer fixes all tensors on $C$. By
Lemma~\ref{lem:stabilizer}, $\dim B'\ge b_H(C)$.

Conversely supply $C$ and an optimal auxiliary for it.
Each determinant with the opposite line is an input in $n+1$
positions. Contract the invariant words of $C$ with these inputs.
This produces the determinant products of \eqref{eq:delta}.
Pairings and the first fundamental theorem complete the proof.
\end{proof}

If $h\ge2$, the corresponding compensation could occur as a line
in a tensor product of several auxiliary positions. Its occurrence
there need not force any specified summand in $H^1$.

\subsection{A permutation orbit}

Here and below write $P_N=\Q^N/\Q\one$ and $\bar e_i$ for the
images of the coordinate vectors. The next lemma applies to both
Hodge and Frobenius characters. All character spaces in its
statement are rationalized after removing torsion.

\begin{lem}[Sparse representatives]\label{lem:sparse}
Let $N\ge6$ be even and $2\le r<N/2$. Suppose the original
labels are $\pm\bar e_i$ in $P_N$, with an invariant using each
positive label once. Assume that for every auxiliary the joint
labels admit an equivariant linear projection onto $P_N$ fixing
the original labels. Suppose the acting finite group induces at
least $\mathfrak A_N$ on the coordinates, and all auxiliary labels
occur with their negatives. Assume further that each invariant
component has label sum zero. Then every sufficient auxiliary
has dimension at least
\[
 c_N\bin Ns,\qquad s=\ceil{N/(2r)},\qquad
 c_6=\tfrac12,\quad c_N=1\quad(N\ge8).
\]
\end{lem}
\begin{proof}
If every projected auxiliary label admits a representative supported
on fewer than $s$ coordinates, it is unique since $2(s-1)<N$.
Use the same representatives for original labels, namely $\pm e_i$.
Opposite labels then have opposite representatives. In any input
the union of supports omits a coordinate because $2r(s-1)<N$.
Its sum, constant modulo the defining relation, is therefore zero
in $\Q^N$. Products, permutations and contractions preserve this
stronger condition. The required positive word has sum $\one$,
a contradiction.

Some projected auxiliary label thus has largest equal-coordinate
block of size at most $N-s$. If the multiplicities are $m_i$,
the permutation orbit has size $N!/\prod_i m_i!$, since a
permutation cannot add a nonzero constant. With any repeated
coordinate its alternating orbit has the same size. With all
coordinates different it has size $N!/2$. Moving mass to the
largest allowed block maximizes the product of factorials, so
the orbit has at least $\bin Ns$ elements. Suppose the largest block
exceeds $N/2$. Translate the majority value to zero.
If the orbit meets its negative, the remaining $b$ coordinates
come in opposite nonzero pairs, with $s\le b<N/2$. The orbit then has size at least
$\bin Nb\bin b{b/2}\ge2\bin Ns$. Otherwise the two orbits already
give this bound. When every block has size at most $N/2$, the
orbit has at least $\bin N{N/2}$ elements, also in the all-distinct
case. For $N\ge8$ this is at least $2\bin N{\ceil{N/4}}$.
To check the latter inequality start at $8,10$ and increase $N$
by four. With $m=N/2$ and $k=\ceil{m/2}$ the ratio increases since
\[
 (k+1)(2m-k+1)(2m-k+2)(2m-k+3)>(m+1)^2(m+2)^2 .
\]
Substitution of $m=2z,2z+1$ gives polynomials with positive
coefficients in the difference. The auxiliary has at most twice
its dimension in positions. Dividing by two proves the assertion.
\end{proof}

\begin{cor}\label{cor:many}
Fix odd $n\ge5$. There are simple non-CM $dn$-folds with
$R=H=(n+1)/2$ for all even $d>2H$ and with
\[
 b_H(X)\ge d+c_d\bin d{\ceil{d/(2H)}} .
\]
\end{cor}
\begin{proof}
Take $F_0$ with normal closure group $\mathfrak S_d$ and half
of its signature differences equal to $1$, half to $-1$. Such
totally real fields are constructed in \S\ref{sec:fixedp}.
Differences of balanced sign vectors span the sum-zero hyperplane,
so $\mathcal K=\Z\one$ and the signed determinant characters are
distinct, giving $\dim C=d$. In a joint Hodge group take a rational
maximal torus. Its projection to the original CM torus is surjective.
The pullback on rational character spaces has a Galois-equivariant
retraction by averaging over a common splitting group. Apply
Lemma~\ref{lem:sparse} to $C$, and then
Proposition~\ref{prop:multiplace}. The original blocks are
inequivalent, have multiplicity one and form a single orbit.
Their commutant is $K'$, proving simplicity. The derived action
is nontrivial.
\end{proof}

For $n=5,d=6$ the balanced sign list gives cost six, since the
unique positive relation already has length $2H=6$. With the
same signature at all six places there is just one opposite pair
of determinant characters, so the cost is one. This finishes
Theorem~\ref{thm:unitary}.

\section{Potential Tate tensors and local orbits}\label{sec:orbits}

Let $A$ descend to $\F_q$. Replace $q$ by a square if necessary,
and write $\pi$ for a Frobenius root on $H^1$. We use the
additive notation $x_\pi$ for the class of $\pi/\sqrt q$ modulo
roots of unity. Passing from $q$ to $q^a$ raises every normalized
root to its $a$th power and preserves all relations. The semisimplicity
of Frobenius on abelian varieties identifies potential Tate tensors
with even words having sum zero in these labels.

\subsection{From roots to functions}

Choose a finite Galois CM field $P$ containing the roots. Such a
field exists because complex conjugation acts on each root by
$\pi\mapsto q/\pi$, commutes with the Galois action on the splitting
field and can be made nontrivial by adding an imaginary quadratic
field. With $\Gamma,\Delta,w$ as in Theorem~\ref{thm:finite},
identify the primes over $p$ with $\Gamma/\Delta$. The label is
represented faithfully by
\begin{equation}\label{eq:label}
 x_\pi(v)=2\,\frac{\ord_v(\pi)}{\ord_v(q)}-1.
\end{equation}
Its values lie in $[-1,1]$ and it changes sign under conjugation.
A product of normalized roots with trivial valuations here is a
unit at all finite places and has absolute value one everywhere
at infinity. Kronecker's theorem gives precisely the torsion
ambiguity. Thus the test works for joint products as well, in a
common field.

For an orbit $O$ let $m(O)$ denote the least common multiple in
\eqref{eq:localprice}. The following two facts explain why the
minimum there can be taken over one fixed field.

\begin{lem}[Realization and projection]\label{lem:project}
Every nonzero orbit $O$ on $P$ is realizable, up to a finite
extension of the ground field, at cost $|O|m(O)/2$. Given an
arbitrary auxiliary abelian variety, its labels can be projected
to tables on $P$ in a way which fixes the original labels, preserves
all zero sums and duality, and does not increase total dimension.
\end{lem}
\begin{proof}
For $y\in O$ prescribe the normalized valuations
$\ord_v(\gamma)/\ord_v(q)=Ny(v)/4$ at $v\mid p$ and zero
elsewhere. Choose $N$ even and sufficiently divisible to clear
denominators and principalize the resulting fractional ideal.
Then
\[
 \pi_y=q^{N/2}\gamma/\bar\gamma
\]
is an integral Weil $q^N$-number with slopes $(1+y(v))/2$.
Indeed the prescribed valuations are antisymmetric and the
quotient has complex absolute value one. Conjugates with equal
tables differ by roots of unity. Raise all the numbers to a
common power to kill these finitely many differences. The
conjugates are now indexed exactly by $O$. A nonzero orbit has
no real root, and the local degrees over $p$ are the lengths of
the $\Delta$-orbits. The Honda--Tate multiplicity criterion
\cite[Theorem 2.1, condition $(\mathrm d')$]{Orders} is integrality
of each local sum of slopes multiplied by the common multiplicity.
This gives $m(O)$. The zero table is supplied by a supersingular
elliptic curve.

For the converse enlarge to a common Galois splitting field $P'$
and average each root table under $H=\Gal(P'/P)$. The resulting
function is constant above a prime of $P$ and is still in the
allowed range. This averaging commutes with translations because
$H$ is normal. Consider one orbit of distinct actual auxiliary
roots, each of multiplicity $m$. Its $H$-orbits have a common
size $l$. The number $k$ of such orbits mapping to a given
averaged label is also constant by transitivity. Thus the original
orbit has $lk|O|$ roots.

Choose a prime of $P'$ over $w$. The inverse image of
$J\in\Delta\backslash O$ is a union of actual local orbits. Its
total slope sum is
\[
 lk\sum_{y\in J}\frac{1+y(w)}2 .
\]
Multiplying by $m$ gives an integer. It follows that $m(O)$
divides $mlk$ and the projected cost does not increase. An orbit
collapsing to zero costs at most its original dimension as well.
No inclusion of the local decomposition group in $H$ has been
used. Averaging is linear and fixes the original functions, so has
the asserted compatibility with tensor operations.
\end{proof}

\subsection{An integer test at any place}

\begin{prop}\label{prop:orbit}
For a collection of paid orbits and the original labels, let $D_r$
be the integral lattice on all distinct oriented labels generated
by counts of even zero-sum words of length at most $2r$, including
the pair counts. On the original labels alone form
\begin{equation}\label{eq:parity}
 K_{\rm ev}=\left\{a\in\Z^{I_A}:
        \sum_x a_x x=0,\quad\sum_x a_x\in2\Z\right\}.
\end{equation}
The exact minimum in Theorem~\ref{thm:finite} is the least total
price for which $K_{\rm ev}\subset D_r$, extending counts by zeros.
For a budget $U$ it suffices to enumerate tables whose individual
slopes have denominators at most $2U$.
\end{prop}
\begin{proof}
Every integral vector in \eqref{eq:parity} becomes a nonnegative
even word after adding pair counts. Projection in
Lemma~\ref{lem:project} sends input counts and contractions to
short counts and pairs. This proves necessity for the projected
list, with duplicate labels identified. Conversely realize the
chosen orbits simultaneously and apply the integral elimination
of \S\ref{sec:integral}. The multiplicities provide perfect
pairings, and arbitrary powers allow reuse of a position. At
the zero label the relation is $2e_0$, so the parity condition
must be retained.

For a label in a local orbit $J$, the slope denominator divides
$m(O)|J|$, which is at most $2U$. All the other primes are
obtained by translation. Each of the finitely many rational
tables can therefore be tested for the required symmetry and
priced by \eqref{eq:localprice}. A basis of \eqref{eq:parity} is
obtained by adding a variable $z$ with $\sum a_x=2z$ to the
integer kernel problem. Column Hermite form tests the inclusion.
\end{proof}

In particular a supersingular reduction has cost zero already at
$r=1$. At other reductions the relevant input to the formula is
the entire equivariant table of valuations. A list of Newton slopes
at a single place omits the incidence of the conjugate labels.

\section{A uniform construction in positive characteristic}
\label{sec:binary}

A direct enumeration in a splitting field makes the upper bound
depend badly on its degree. We instead follow the Galois translates
of short additions used to express integral relations. Two
compressions are useful. The coefficients of a relation can be
read one binary digit at a time, and a balanced tree for each
digit needs only small proper subsums.

\subsection{Primitive relations and divided letters}

Take representatives $x_1,\ldots,x_m$ for the distinct nonzero
opposite pairs of original labels, $m\le g$. Regard these as the
columns of a rational matrix of function values. Let $D$ be the
least common multiple of the original slope denominators.
For each distinct slope its denominator divides its total
multiplicity in the Newton polygon, by local integrality. The
multiplicities sum to $2g$, hence
\begin{equation}\label{eq:landau}
 D\le L_g=\max_{\substack{d_i\ge1\\\sum_i d_i\le2g}}
                        \lcm_i d_i .
\end{equation}
The entries of the matrix after multiplication by $D$ are integers
of absolute value at most $D$.

\begin{lem}\label{lem:circuits}
The integral kernel of a rational matrix is generated over $\Z$
by the primitive relations of minimal nonempty support. With the
bounds above, every coefficient of such a relation has absolute
value at most $(2gD)^g$.
\end{lem}
\begin{proof}
Keep a basis of the rows. At a prime $\lambda$ choose a nonsingular
maximal square submatrix whose determinant has minimal
$\lambda$-adic valuation. Express every other column in this basis.
Cramer's rule makes its coordinates integral in $\Z_{(\lambda)}$.
The resulting fundamental relation has minimal support, and its
primitive integral version has a unit in the distinguished
nonbasis position. Elimination in these positions generates the
kernel locally. The quotient vanishes after localization at every
prime and is zero. Rank zero is immediate. On a minimal support
the relation is unique up to scaling. Using maximal minors on
independent rows and Hadamard's inequality gives the bound.
\end{proof}

Supply the zero label if necessary and write $[y]$ for an oriented
letter modulo the short count lattice. Put $\partial y=[y]-[0]$.
Pairings and a four-position input give
\begin{equation}\label{eq:add}
 2[0]=0,\qquad \partial(-y)=-\partial y,\qquad
 \partial(y+z)=\partial y+\partial z
\end{equation}
whenever the indicated letters are available. This subtraction of
the zero letter lets us work with primitive relations even when
their length is odd. At the end, the total number of original
positions is even.

Set $C=4(g+1)$ and supply $jx_i/C$ for $1\le j\le C$ with their
negatives. It follows that $\partial x_i=C\partial(x_i/C)$.
For a primitive relation $a=(a_i)$ of minimal support put
\[
 q_i(t)=\operatorname{sgn}(a_i)\lfloor |a_i|/2^t\rfloor,\qquad
 e_i(t)=q_i(t)-2q_i(t+1),\qquad
 y_t=C^{-1}\sum_i q_i(t)x_i .
\]
Let $J=1+\ceil{\log_2((2gD)^g+1)}$. Then $y_0=y_J=0$.
Writing $q_i(t)$ as $a_i/2^t$ plus an error of magnitude less than
one gives $\|y_t\|_\infty\le g/C$, since $a$ is a relation.
For $t$ descending from $J-1$ to zero use
\begin{equation}\label{eq:binary}
 y_t=2y_{t+1}+z_t,\qquad
 z_t=C^{-1}\sum_i e_i(t)x_i,\qquad e_i(t)\in\{-1,0,1\}.
\end{equation}
Construct $z_t$ by recursively bisecting its nonzero positions
into two parts of sizes differing by at most one. Every subsum
has norm at most $g/C$, and $\|2y_{t+1}\|_\infty\le2g/C$. Thus
all intermediate functions have norm at most one and all their
slopes have denominators dividing $2CD$.

Applying \eqref{eq:add} in the trees and then in \eqref{eq:binary}
gives $\sum_i a_i\partial(x_i/C)=0$. Multiplication by $C$ proves
$\sum_i a_i\partial x_i=0$. We only multiply a relation in the
quotient, so no loss of torsion is possible. By
Lemma~\ref{lem:circuits} and parity this proves the inclusion of
Proposition~\ref{prop:orbit} for the original labels.

\subsection{Counting all translated trees}

\begin{prop}\label{prop:binary}
For every $g\ge1$ and $r\ge2$,
\[
 B_{r,p}^{\ta}(g)\le
 10^5(g+1)^7 L_g\,2^{3g/2}\le 2^{700}(g+1)^{14}3^g .
\]
\end{prop}
\begin{proof}
We may work at $r=2$. For a support there are at most two oriented
primitive relations. The Galois group acts by signed permutation
on the original columns. It preserves minimal supports and the
signed integer-part functions commute with the action. Therefore
the complete labels $y_t,2y_{t+1},z_t$ over all conjugates require
at most $6(J+1)2^m$ entries. A proper node in a digit tree has at
most $\ceil{m/2}$ signed positions. Even if a conjugate changes the
chosen bisection, all these nodes together use at most
\begin{equation}\label{eq:treecount}
 \sum_{j=0}^{\ceil{m/2}}\bin mj 2^j
       \le 2^{m+\ceil{m/2}}
\end{equation}
labels. The point is that these partial sums contain only digits,
so their price is independent of how many relations use them.
Add $1+2mC$ for the zero and the divided letters. By
Lemma~\ref{lem:project} one can take multiplicity $2CD$ for all
nonzero labels. Since $D\le(2g)!$ gives $J\le10(g+1)^3$, summing
these bounds proves the first inequality.

We include an elementary estimate to absorb $L_g$ in the second
inequality. Write $L(t)=\lcm(1,\ldots,t)$. Then
\[
 L(2t)\ \mid\ L(t)\bin{2t}t .
\]
For a prime whose maximal power increases, the new power lies in
$(t,2t]$ and contributes a carry to the binomial coefficient.
Iteration gives $L(256)\le2^{510}$. For $d\ge257$,
$d\le(3/\sqrt8)^{d/2}$ by monotonicity of $(\log d)/d$ and the
inequality $257^4\,8^{257}<9^{257}$. In \eqref{eq:landau} take
the least common multiple of all small entries and the product
of the others. This gives $L_g\le2^{510}(3/\sqrt8)^g$, as required.
\end{proof}

This supplies the finite budget for Theorem~\ref{thm:finite}.
The bound and the exact test are independent of the auxiliary
coefficient prime $\ell$.

\subsection{Large costs at a prescribed prime}\label{sec:fixedp}

Fix any prime $p$ and an even $n\ge6$. We first construct a totally
real Galois extension $P_0/\Q$ with group $\mathfrak S_n$ in which
$p$ splits completely. Use weak approximation on the coefficients
of a monic polynomial of degree $n$. Require distinct real roots
and distinct roots in $\Q_p$. These are open conditions, even
when there are too few distinct residues modulo $p$. At three
other sufficiently large primes impose squarefree factorization
patterns
\[
 (n),\qquad (n-1,1),\qquad (2,1^{n-2}).
\]
The splitting group is transitive, a point stabilizer is transitive
on the other points, and the group contains a transposition.
It is therefore $\mathfrak S_n$. This also supplies the totally
real degree $n$ fields used in Corollary~\ref{cor:many}.

Compose $P_0$ with an imaginary quadratic field split at $p$.
The Galois group is $\mathfrak S_n\times\{\pm1\}$. Index the primes
over $p$ by $(\sigma,\epsilon)$ under left translation. Fix a
balanced sign list $(s_1,\ldots,s_n)$ and put
\begin{equation}\label{eq:balanced}
 x_i(\sigma,\epsilon)=\epsilon s_{\sigma^{-1}(i)} .
\end{equation}
The $2n$ functions $\pm x_i$ form one orbit. The differences
of balanced sign lists span the sum-zero hyperplane, so the sole
relation on the $x_i$ over $\Q$ is their sum. By
Lemma~\ref{lem:project}, all slopes are zero or one and the
multiplicity is one. We get an ordinary simple $n$-fold which
remains simple over every finite extension, since all powers
retain $2n$ distinct conjugates.

In the joint rational span of the labels of any enlargement,
average a projection to the original $\Q^n/\Q\one$ over the common
finite Galois group. Lemma~\ref{lem:sparse} gives the lower bound
$c_n\bin n{\ceil{n/(2r)}}$ whenever $n>2r$. For odd $g$ take
$n=g-1$ and append any elliptic curve. A sufficient auxiliary
for this larger target, together with that elliptic curve, suffices
for the original one. The cost can therefore fall by at most one.
Stirling's formula proves the remaining bound in
\eqref{eq:entropy}, completing Theorem~\ref{thm:growth}.

\section{Specialization and good reduction}\label{sec:arithmetic}

We prove Theorem~\ref{thm:reduction}. The choice of a number-field
point and the distribution of Frobenius at that point are two
separate steps. We specify the point first, so that the use of
Mumford--Tate comparison in the second step has unconditional
instances in every stated dimension.

\subsection{A choice of number-field fibers}

\begin{lem}\label{lem:select}
For every balanced unitary domain of \S\ref{sec:middle} with
$n\ge6$ even, and for every middle representation defining $M_k$
with odd $k\ge3$, there is a Hodge generic number-field fiber
satisfying the Mumford--Tate equality at all primes.
\end{lem}

\begin{proof}
Take a connected Shimura variety for the generic Mumford--Tate
datum, at sufficiently small neat level and over a finite extension
of its reflex field. For the middle exterior power use the datum
of $X_{2k}\times E$. Formula \eqref{eq:letters}, the coefficient
idempotents and the rational eigenspace of the star operator
give a rational representation of this datum. Indeed the star
commutes with the derived group, the circle on the twist, and
the weight homotheties. A polarization at a generic point is a
similitude tensor for the generic group and retains positivity
on the connected domain. The representation has weight one.
It therefore gives a morphism to a Siegel datum, and after
shrinking the level one obtains an abelian scheme by pullback.
These constructions use the canonical models and functoriality
of Shimura varieties \cite{Milne}.

Embed the function field in $\C$ at a Hodge generic point. Such
an embedding can avoid both the proper Hodge loci and the proper
closed subvarieties defined over the countable field of definition.
On either target the generic Mumford--Tate group is the product
of the weight homotheties and the image of the semisimple derived
group, up to finite intersection. For the balanced representation
the central circle shift is zero. For the middle representation
this is the equality $c_k=0$.

On the connected arithmetic quotient the monodromy of the
local system contains the image of an arithmetic subgroup of the
derived group. In fact the covering symmetric domain trivializes
the local system, and the intersection of the arithmetic group
with the derived group acts by the specified representation.
The derived real group is noncompact simple up to center.
Borel density \cite{Borel} gives Zariski density in its image.
By comparison of finite topological and geometric \'etale covers,
the connected geometric $\ell$-adic monodromy contains the derived
image after extension to $\Q_\ell$. The rational equations of the
topological image give the same Zariski closure after scalar
extension. The arithmetic image has infinite similitude character
from the cyclotomic action. Together with the inclusion of connected
monodromy in the Mumford--Tate group, this proves equality at a
single prime on the generic fiber.

Now use the specialization theorem of Serre and Noot
\cite[Proposition 2.11]{Lom} over the finitely generated function
field. It supplies a number-field specialization preserving both
the Mumford--Tate group and the chosen $\ell$-adic group under
compatible identifications. The inclusion just used and the
independence of the equality from $\ell$ are
\cite[Theorems 2.12 and 2.13]{Lom}. If one keeps the original
standard object and the coefficient elliptic curve in the family,
one can apply specialization to the product and project the
preserved groups to the desired factor. Equivalently, the
closed-point construction on the Shimura variety uses the
$\ell$-Galois generic points of \cite[Fact 3.3.1.1 and
Proposition 6.2.1]{CK}. This proves the assertion.
\end{proof}

For the rest of the argument take a finite extension over which
the algebraic monodromy is connected and all geometric
endomorphisms are defined. In the unitary case include $K$ in
the base field. Densities refer to prime ideals in this enlarged
number field, ordered by norm. The same argument from this point
on applies to any prescribed Hodge generic fiber with the
Mumford--Tate equality, in particular on invoking
\cite[Theorem 1.1]{Omt}.

\subsection{Relations at a generic reduction}

\begin{lem}\label{lem:torus}
For a fixed number-field abelian variety with connected monodromy
and the Mumford--Tate equality, at a density-one set of good places
the relations among normalized Frobenius roots modulo torsion
are exactly the integral relations among the weights of a maximal
torus of the Hodge group, with a suitable numbering.
\end{lem}
\begin{proof}
Fix a coefficient prime $\ell$. A semisimple Frobenius element
can be conjugated into a maximal torus of the Mumford--Tate group.
Squaring each weight and dividing by the multiplier removes the
homothety. The resulting characters restrict to twice the Hodge
weights. Squaring does not change relations modulo torsion.

Only finitely many additional relation tests can be needed.
Indeed in fixed dimension $a$ the rows of the slope matrix have
entries with denominators at most $2a$. There are finitely many
different rows, and deleting repeated rows leaves the kernel
unchanged. By \eqref{eq:label} the resulting rational kernel
determines the integral relations modulo torsion. For each possible
strict enlargement choose one integral vector outside the weight
kernel. The torsion order of the corresponding product of squared
normalized roots is bounded uniformly, since it lies in a splitting
field of degree at most $(2a)!$. Raise to a common multiple of
these orders.

Each extra test now requires a nontrivial character on the fixed
torus to take the value one. Its Weyl translates give a proper
closed condition on the conjugacy quotient, hence a proper
conjugation-stable closed condition on the group. The compact
$\ell$-adic image meets such a set in Haar measure zero. Indeed
every open subgroup is still Zariski dense by connectedness, and
a nonzero analytic equation which vanishes on no open set has
zero set of measure zero in local analytic coordinates. Approximation
by finite quotients and Chebotarev give density zero. Excluding
the finite union proves the claim.
\end{proof}

For $M_k$ these weights are the indicators of $k$-subsets of a
$2k$-set modulo the constant vector. A zero-sum word gives a
zero-one matrix with row sums $k$ and equal column sums. If the
first two rows overlap in a one, they also overlap in a zero.
Among the remaining rows some row has zero in the first chosen
column and one in the second, by equality of column sums. Exchange
these entries with the second row. This is a four-position
relation and decreases the overlap. Repetition gives a complementary
pair which can be removed. Induction and \S\ref{sec:integral} give
$b_2^{\ta}=0$. The cost has fallen from $2k$ to zero.

For comparison, the Mumford tensor representation of
\S\ref{sec:count} has maximal-torus weights $\{\pm1\}^k$ up to
a common normalization. In each coordinate two rows may interchange
their signs independently by a four-position relation. A zero sum
thus reduces to opposite pairs. At a maximal-torus reduction
$b_2^{\ta}=0$ again, while $2^{k-1}>k$ gives extra relations beyond
pairings and hence $b_1^{\ta}=\infty$. For the monodromy hypotheses
and splitting behavior of generalized Mumford type see Thakur
\cite[Theorem 1.1 and Proposition 3.2]{Thakur}.

\subsection{The balanced determinant}

For the balanced $n$-fold the complex obstruction is the original
determinant, with $H_j=n/2$. This is the balanced case of
Jiang's Remark 6.2 in \cite{J}. At the places of
Lemma~\ref{lem:torus} the normalized labels are
$\pm\bar e_i$ in $P_n$. We need a large permutation group on
these labels even after auxiliary eigenvalues are included.

Apply Zywina \cite[Theorem 1.5]{Zywina} to this absolutely simple
variety, over the connectedness field, using a fixed finite
coefficient extension containing a splitting field of the
Mumford--Tate group. On a density-one set of places the Galois
group of the roots over that extension has the order of the
Weyl group, here $n!$. Thus the splitting group over $\Q$ has
order at least $n!$. Its action on the labels is faithful since
their $2n$ values are distinct. A signed permutation preserving
the unique all-positive relation must have a single overall sign.
Complex conjugation supplies that sign, so the permutation
subgroup has index at most two in $\mathfrak S_n$. In particular
it contains $\mathfrak A_n$. Projection by averaging in the joint
space of root labels now gives the lower bound of
Lemma~\ref{lem:sparse}, with no restriction on the auxiliary.

For the upper bound restrict also to primes of absolute residue
degree one, excluding finitely many ramified primes. This preserves
density one and ensures that $p$ splits in $K$. The local
decomposition group preserves the positive block of $n$ roots
chosen by one embedding of $K$. To see this, for each Frobenius
power its two block traces are recovered from the full trace and
the trace after multiplication by $i\in K$. These traces are
rational since the operators are rational endomorphisms of the
reduction. Newton's identities put the block polynomial over $K$.
The two blocks agree with the standard and dual blocks in the
torus identification.

Write $x_1,\ldots,x_n$ for the positive labels in function form.
Set $s=\ceil{n/(2r)}$. In addition to zero take all translates
and negatives of the labels given by
\begin{equation}\label{eq:averages}
 \frac{j}{s}x_i\quad(1\le j\le s),\qquad
 y_I=\frac1s\sum_{i\in I}x_i\quad(2\le |I|\le s).
\end{equation}
The common denominator $s$ will permit groups of unequal cardinality.
Each slope of $y_I$ is
\begin{equation}\label{eq:subsetslopes}
 \frac{s-|I|}{2s}+\frac1s\sum_{i\in I}
                     \mathrm{slope}(\pi_i).
\end{equation}
A repeated index gives the first family in this formula.
At each size the signed subset labels are distinct, since
$s<n/2$ and the only relation on the positive labels is the
constant vector. Along a local orbit of subsets the number of
occurrences of each original index is constant on each original
local orbit. The original roots have multiplicity one, so their
slopes sum to integers on these local orbits. It follows from
\eqref{eq:subsetslopes} that $2s$ times each new local sum is
integral. The first family satisfies the same test. Applying
Theorem~\ref{thm:finite} costs at most
\[
 1+2s\left(ns+\sum_{j=2}^s\bin nj\right).
\]

Finally use the differences $\partial x$ of \eqref{eq:add}.
First $\partial x_i=s\partial(x_i/s)$. Partition the $n$ indices
into $2r$ nonempty groups of sizes at most $s$. Within each group
add the divided letters by four-slot relations, using
\eqref{eq:averages} for partial sums. The resulting group labels
form a single zero-sum word of length $2r$. Repeating its relation
$s$ times proves the original determinant relation, since $n$ is
even. Together with the pairings it generates the original integral
kernel. As $s\le\ceil{n/4}$, the sum of binomial coefficients is
$O(\bin ns)$ and the same bound holds for $ns$ since $s\ge2$.
Stirling's formula proves the logarithmic assertion, completing
Theorem~\ref{thm:reduction}. Each variety has its own density-one
set. Only the finitely many $r$ for that dimension have been
intersected.

\subsection{The local multiplicity of an average}

The factor $s$ in the estimate deserves attention. For a Weil
number $\pi$ over $\F_q$ one has
\[
 \frac{\ord_w(\pi^N)}{\ord_w(q^N)}
       =\frac{\ord_w(\pi)}{\ord_w(q)} .
\]
The local invariant, up to the convention of opposite algebra,
is the slope multiplied by the local degree of the root field,
modulo $\Z$. There is no further multiplier $N$. For instance
in \eqref{eq:balanced} choose $s$ indices of which exactly one has
slope one at the given prime. Their average has slope $1/s$.
The prime splits completely, so this is a linear local factor.
The labels stay distinct under common extension, and the
multiplicity must be divisible by $s$ at every level. This example
concerns the cost of the specified label. A lower bound for every
possible alternative auxiliary requires a separate argument.

There is a useful case in which the leading constant follows from
the orbit formula. Suppose $2r\mid n$ and every local orbit sum
of slopes at the top size $s=n/(2r)$ is integral. Then the top
labels cost at most $\bin ns$. Bisect each top subset into pieces
as equal as possible and proceed recursively, keeping the same
denominator $s$. All proper pieces have size at most $\ceil{s/2}$.
The extra cost is at most
\[
 1+2s\left(ns+\sum_{j=2}^{\ceil{s/2}}\bin nj\right)
     =o\left(\bin ns\right)
\]
for fixed $r$ as $n$ grows. Along any such sequence the lower
bound gives $b_r^{\ta}(X_v)\sim\bin ns$. No power-of-two
hypothesis on the group size is needed.

\section*{Computational material}
\addcontentsline{toc}{section}{Computational material}

The accompanying source archive contains the integral calculations
for Example~\ref{ex:prices}. The single-factor calculation enumerates
all subsets in increasing cost, retaining ties for the joint test.
It tests membership by comparing column Hermite forms before and
after adjoining the required columns. An independent calculation
in small ranks keeps both members of each dual pair. The remaining
checks cover weight widths, the decomposition \eqref{eq:pieri},
primitive kernels, signed partial sums, orbit sizes and local
multiplicities.

\end{document}